\documentclass[a4paper,11pt]{article}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[utf8]{inputenc}
  \usepackage[T1]{fontenc}
\else
  \usepackage{fontspec}
\fi
\usepackage{lmodern,amsmath,amssymb,booktabs}
\usepackage[margin=30mm,headheight=14pt]{geometry}
\usepackage{microtype,parskip,xcolor}
\definecolor{ink}{HTML}{184B64}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Rigidity of Continuous Tetration},pdfauthor={Etsuo Kato},
  pdfsubject={Continuous iteration and Abel functions},pdfdisplaydoctitle=true}
\newcommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\makeatletter
\def\ps@paper{\def\@oddhead{\small\color{ink}\textsc{Etsuo Kato}\hfil\textit{Rigidity of Continuous Tetration}}%
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\small\thepage\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\title{\bfseries Rigidity of Continuous Tetration}
\author{Etsuo Kato\\[2pt]\small\href{https://orcid.org/0009-0009-4172-0817}{ORCID 0009-0009-4172-0817}}
\date{\small 2 January 2027}

\begin{document}
\maketitle
\pdfbookmark[1]{Abstract}{abstract}
\begin{abstract}
At a fixed base the exponential recurrence propagates one unit of
height. As the base varies, it propagates the integer height derivatives
from a single unknown function, the height derivative at one. We ask
which observations can determine that function and what it determines in
turn. A quotient of a complex cell converts a sharp endpoint condition
into a removable singularity problem. The same quotient, cut along its
real circle, turns a local forecasting rule into a law for the
fractional height. We relate the endpoint density of that law to the
time taken by a vector field to double the logarithm of the base. This
gives a route from the phase law to the infinite dimensionality of every
Kneser pair. For general smooth interpolations we derive the quadratic
test for a finite pair and explain why its three-dimensional spaces form
a direct sum. We follow the failure of directness for algebraic
coefficients down to two adjacent pairs, including the case of rational
powers. On compact intervals above the critical base we obtain two sharp
rates for spaces with a common fixed lower height. The ratio of the
minimum distance between their unit spheres to the Hausdorff distance
between those spheres is comparable to the square of a tower weight. The
smaller scale also governs the best six-point evaluation matrix in the
monomial basis. For the moving pairs \((i,i+1)\) and \((i,i+2)\) we
determine the sharp order of the minimum distance using two observation
scales. Allowing a double zero in the first numerator at the coordinate
of the left endpoint \(\alpha\) reduces this distance by a factor
comparable to \(T_{i-1}(\alpha)^2\) relative to the case of a constant
first numerator.



\end{abstract}

\section{Introduction}\label{introduction}

There are two ways to read the value \(x^x\). It is the second member
after \(1\) of a list of towers. It is also a point on a curve
parametrized by height. The first reading makes differentiation with
respect to \(x\) legitimate. The second introduces another derivative
whose value is still to be chosen. To compare them, imagine observing
the output at a height just above two and explaining the observation by
a small change of base at exactly two. The conversion factor is \[
\frac{\partial_t K(x,2)}{(x^x)'}=
\frac{\log x}{1+\log x}\,\partial_t K(x,1).
\] On the right one factor is fixed by the recurrence. The other can be
any smooth positive function in a real model. In the Kneser model its
reciprocal is the endpoint density of a specific distribution on
\([1,x]\).

This calculation organizes the survey. At first we keep the base fixed
and choose a coordinate for the iteration. We then vary the base, with
the integer height fixed, and study the vector fields obtained by the
preceding experiment. Finally we return to one base and ask which
probability law gives the required endpoint density without having to
prescribe the derivative. The direction of the inverse in each
experiment is essential.

\subsection{Reading guide}\label{reading-guide}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  Sections~1 and 2 describe the real freedom, construct the complex
  quotient, and derive the endpoint test and large-base estimates. The
  analytic inputs are Koenigs linearization, uniformization, distortion
  estimates and analytic dependence for the Beltrami equation.
\item
  Sections~3 and 4 give the differential calculation. They can be read
  first, taking only the speed bounds and real analyticity from Section~2.
\item
  Section~5 and the appendix treat linear relations. The appendix gives
  the low-height identity in the original signed convention. The general
  argument uses positive denominators, which also accommodate fractional
  powers.
\item
  Section~6 starts independently with forecasts on the real line. Its
  last part uses the quotient of Section~2. Section~7 returns to the
  first experiment and studies conditioning.
\end{enumerate}

The survey develops the short account in \cite[§4]{S}. The main source
results are \cite{1} on complex normalization, \cite{2} on pairs, \cite{3}
on forecasts and \cite{4} on linear relations. We give proofs of the main
statements from those four papers that we use, reorganizing the
arguments around the height derivative. We make no priority claim for
these characterizations. The point of treating them together is that the
quantity left free by one experiment is accessible to another. The
quantitative results in Propositions~7.1, 7.2, 7.4 and 7.5 and Corollary~7.3 are supplementary results of this survey. They are not statements
taken from \cite{1}--\cite{5}. For a fixed lower height \(i\) we compare
the spaces associated to \((i,j)\) and \((i,k)\) uniformly over \(k>j\).
The choice of metric matters because a quadratic numerator can vanish
twice at the endpoint where the perturbation is largest. When the common
lower height increases, normalization at the opposite endpoint can
suppress the perturbation still further.

Neither the definability results of \cite{5} nor the arithmetic
applications of \cite{1} enter the proofs.

\subsection{Domains and conventions}\label{domains-and-conventions}

Write \(\eta=e^{1/e}\) and \(\mathbb H=\{z:\operatorname{Im}z>0\}\). We
use \(b\) for a fixed base and \(x\) for a variable base in the
differential calculation. After Section~2 the letter \(L\) is reused for
the real logarithm of the variable base. A prime on \(A_b\)
differentiates its argument. A prime on \(T_n\) differentiates the base.
A subscript \(s\) on a function denotes differentiation in the specified
coordinate unless it labels a distribution. All Lie algebras and linear
relations use real constants. Complexification in Section~5 is a device
for detecting poles.

For positive functions \(u,v\), the notation \(u\asymp v\) means that
both ratios are bounded. Constants in an endpoint estimate may depend on
the fixed base. In a large-base estimate they are independent of all
sufficiently large bases. An asymptotic statement for given integer
indices keeps those indices fixed unless a height limit is explicitly
indicated.

\section{1. A recurrence leaves a periodic
choice}\label{a-recurrence-leaves-a-periodic-choice}

Let \(f_b(x)=b^x\) for \(b>e^{1/e}\). An increasing Abel coordinate
\(A_b\) satisfies \(A_b(f_b(x))=A_b(x)+1\). Its inverse \(K_b\)
satisfies \(K_b(t+1)=b^{K_b(t)}\). We normalize \(A_b(1)=0\). The
height-one value is then \(b\).

If \(h(t+1)=h(t)+1\), \(h(0)=0\) and \(h\) is an increasing
diffeomorphism of the line, the coordinate \(h\circ A_b\) has the same
integer observations. Its inverse is \(K_b\circ h^{-1}\). Whenever the
inverse is differentiable, at every integer \(n\) in the domain,
\[
(K_b\circ h^{-1})'(n)=K_b'(n)/h'(0).
\]

For \(h(t)=t+\epsilon\sin(2\pi t)\), \(|2\pi\epsilon|<1\), this divides
every speed by \(1+2\pi\epsilon\). If \(\epsilon\) depends smoothly on
the base, the factor varies with the base. The distinction matters
because the Lie bracket differentiates in the base variable.

\textbf{An elementary realization of arbitrary positive speed factors.}
Fix a smooth function \(c(b)>0\). Put
\[
r(b)=\frac{c(b)-1}{c(b)+1},\qquad
h_b(t)=\int_0^t\frac{1-r(b)^2}{1-2r(b)\cos(2\pi u)+r(b)^2}\,du.
\]

The integrand is positive and its mean over one period is one, by the
geometric series expansion \(1+2\sum_{k\ge1}r^k\cos(2\pi ku)\). The
series converges locally uniformly in the base. Thus \(h_b\) has the
required translation law and \(h_b'(0)=c(b)\). Every smooth positive
rescaling of the integer speeds can be obtained on a real interval by
taking the reciprocal factor as \(c\). Writing the denominator as
\((1-r)^2\cos^2(\pi u)+(1+r)^2\sin^2(\pi u)\) shows that this is the
derivative \(c/(\cos^2(\pi u)+c^2\sin^2(\pi u))\) of the analytic
reparametrization of \cite[Real-analytic changes of height]{2}, with the
factor inverted when acting on the inverse coordinate. This construction
makes no assertion about univalence on a complex fundamental region.

\subsection{1.1 The real domain and the complete
freedom}\label{the-real-domain-and-the-complete-freedom}

For \(x>0\) the maximum of \(\log(x)/x\) is \(1/e\), attained only at
\(e\). Thus \(f_b(x)>x\) on the entire real line if \(b>\eta\).
Conversely a real fixed point would give \(A_b(x)=A_b(x)+1\). This is
the reason for the restriction on \(b\) in the global problem. The local
experiments at positive integer heights will work for every \(x>1\).

\textbf{Lemma~1.1 (real coordinates).} Suppose \(A\) is continuous and
strictly increasing on \(\mathbb R\), satisfies the Abel equation there,
and \(A(1)=0\). Its image is \((-2,\infty)\). Every other such
coordinate is \(h\circ A\) for a unique increasing homeomorphism of the
line with \(h(0)=0\) and \(h(t+1)=h(t)+1\).

\textbf{Proof.} The equation at zero gives \(A(0)=-1\). Letting the
argument tend to \(-\infty\) gives the lower endpoint \(-2\). Along the
forward orbit of \(1\) the values are all nonnegative integers. The
intermediate value theorem gives the image. For a second coordinate
\(B\) define \(h=B\circ A^{-1}\) on that image. Extend to any \(t\) by
\(h(t+k)-k\) for sufficiently large positive integers \(k\). The
translation identity makes this independent of \(k\), and any two points
can be compared after the same translation. The inverse construction
interchanges \(A\) and \(B\). Conversely composition gives the required
coordinate.~\(\square\)

If both coordinates are smooth with positive derivatives, this extension
is a diffeomorphism. Strict monotonicity alone would not justify
differentiating the inverse. Even in the analytic class the value of one
derivative does not specify the coordinate. For example \[
h(t)=t+\epsilon\sin^3(2\pi t)
\] has \(h'(n)=1\) for every integer \(n\) and is increasing with
positive derivative for \(6\pi|\epsilon|<1\). The two real
interpolations agree to first order at every integer. They give
identical fields at all these heights. For \(t=1/4\) their height
coordinates differ by \(\epsilon\).

\subsection{1.2 What a real phase change
preserves}\label{what-a-real-phase-change-preserves}

For a differentiable inverse with positive derivative the recurrence
gives \[
\partial_t K_b(t+1)=(\log b)K_b(t+1)\partial_t K_b(t).
\] Consequently the ratio of the derivatives of two interpolations at
successive integer heights, compared at the same height in each
interpolation, is independent of the integer. The Poisson kernel
construction above proves the converse for prescribed positive ratios.
Smoothness in the parameter follows on every compact base interval by
termwise differentiation, since each derivative is bounded there by a
polynomial in the summation index times a geometric sequence with ratio
less than one. The inverse depends smoothly on both variables by the
implicit function theorem. For analytic \(c\) the integral itself is
locally real analytic by the nonvanishing denominator.

There is a second invariant. If \(A\) is differentiable and increasing,
then \[
\int_y^{f_b(y)} A'(u)\,du=1,\qquad
 A'(f_b(y))f_b'(y)=A'(y).
\] The measure with density \(A'\) has mass one on every interval
between consecutive iterates. Composing with \(h\) multiplies it by the
positive periodic function \(h'(A(y))\) of mean one. The interval masses
therefore give no preference among these densities. Section~6 will
supply an independent rule on the quotient circle.

\subsection{1.3 Different uniqueness
problems}\label{different-uniqueness-problems}

Kneser \cite{Kn} approached real analytic fractional iteration of the
exponential through complex function theory. If an Abel coordinate is
available, a square root on the real line is \(A^{-1}(A(x)+1/2)\).
Replacing \(A\) by \(h\circ A\) preserves that square root precisely
when \(h\) commutes also with translation by \(1/2\). For example a
sufficiently small multiple of \(\sin(4\pi t)\) added to \(t\) does so.
Thus even a specified square root leaves infinitely many distinct Abel
coordinates.

Trappmann and Kouznetsov \cite[Criterion~1 and Theorem~1]{TK} impose
injectivity, normalization and coverage by translates on an initial
region. Coverage lets one compare coordinates at an arbitrary complex
height. Their general formulation treats a wider class of maps than the
exponential. Paulsen and Cowgill \cite{PC} pose uniqueness on the inverse
side, for a function satisfying the height equation in the complex
plane. One must specify a branch and an injectivity domain before
translating such a condition into a statement about an Abel function. In
their discussion of the Kneser construction \cite[§4, Theorem~5]{TK},
Trappmann and Kouznetsov also treat the criterion for the constructed
solution. Showing that a distinguished solution covers and deriving
coverage from injectivity for every competitor are logically different
steps. In \cite{1} the cell and the continuations through both open sides
are part of the hypotheses. In this setting coverage can be proved. We
will see exactly where the extra geometric information enters.

Lévy \cite{Lev} connected regular growth with fractional iteration. The
real-variable question of Szekeres \cite{Sz62} and \cite{Sz98} concerns
which fractional iterates should count as regularly growing. It asks for
a selection principle along the real orbit. The growth in Theorem~2.4
below concerns a different limit. There the height stays at one while
the base tends to infinity. An estimate in that limit cannot by itself
settle regularity as the height tends to infinity at a fixed base.
Section~6 supplies yet another selection rule by specifying a
distribution on a circle.

Paulsen \cite{Pa} studies uniqueness conditions and numerical iteration
when the base itself is complex. The deformation used in Section~2.5 has
a more limited purpose. A complex parameter is introduced locally to
prove real analyticity along a real interval of bases. That proof does
not specify a single global branch for complex bases.

\section{2. The complex cell and the speed at height
one}\label{the-complex-cell-and-the-speed-at-height-one}

\subsection{2.1 Geometry before
normalization}\label{geometry-before-normalization}

Set \(\lambda=\log b\), \(f(z)=e^{\lambda z}\) and
\(g(z)=\operatorname{Log}(z)/\lambda\) on \(\mathbb H\). The logarithm
takes arguments in \((0,\pi)\). Write \(L=a+id\) for the fixed point of
\(g\), \(q=|L|\) and \(\theta=\arg L\). Indeed, equating real and
imaginary parts gives \[
\lambda L=\theta\cot\theta+i\theta,\qquad
\lambda=\frac{\theta}{\sin\theta}e^{-\theta\cot\theta}.
\] The second expression increases from \(1/e\) to infinity. Its
logarithmic derivative is \(((1-\theta\cot\theta)^2+\theta^2)/\theta\).
These equations prove existence, uniqueness and real analytic dependence
of the designated point. Other branches of the inverse exponential are
irrelevant to this choice. Put \[
m=\lambda L,\quad R=|m|=\theta/\sin\theta,\quad
\mu=\operatorname{Log}m,\quad \kappa=2\pi\theta/|\mu|^2 .
\] Here \(R>1\), \(\operatorname{Im}\mu=\theta\) and
\(q=e^{\lambda a}\). The two open edges of the cell \[
Q=\{z:\operatorname{Re}z\ge a,\ |z|\le q,\ z\ne L,\ z\ne\bar L\}
\] are the segment \(\gamma=\{a+iy:|y|<d\}\) and the arc
\(\Gamma=f(\gamma)\). On the chord, \(f\) traverses the arc once since
\(\lambda d=\theta<\pi\). At every other point of \(Q\) its modulus
exceeds \(q\).

We work with functions holomorphic in the interior, extending through
each point of both edges with their given values, and satisfying \[
A(f(z))=A(z)+1\quad (z\in\gamma).
\] The identity theorem upgrades this to equality of germs. Distinct
points on paired sides must have different Abel values. They have the
same exponential \(e^{2\pi i A}\). The distinction is the reason for
working both on a cut region and on its quotient.

\textbf{Theorem~2.1 (\cite[A and C]{1}, cell form).} Given any
\(p\in Q\), there exists exactly one injective member with \(A(p)=0\).
For this member \(A(Q)+\mathbb Z=\mathbb C\). The imaginary part tends
to \(+\infty\) at \(L\) and \(-\infty\) at \(\bar L\). For a real
marking the restriction to the upper cell is obtained by Kneser's
periodic conformal mapping construction.

We first construct the solution and identify the conformal map.
Uniqueness will follow from Theorem~2.2. This order avoids assuming
coverage for an unknown competitor.

\subsection{2.2 Keeping track of a full
turn}\label{keeping-track-of-a-full-turn}

The inverse map \(g\) embeds the half-plane in itself with image the
strip of imaginary parts between \(0\) and \(\pi/\lambda\). Its
derivative at \(L\) is \(1/m\). Conjugate to the disk with \(L\) at
zero. The quotient of the resulting map by the variable has modulus
strictly below one on compact concentric subdisks by Schwarz's lemma,
since the image is proper. Iterates thus converge locally uniformly to
\(L\).

Apply Koenigs' local theorem \cite{Mi} to this nonzero attracting
multiplier. The normalized local coordinate \(\chi_0\) extends by \[
\chi(z)=m^n\chi_0(g^{\circ n}(z))
\] once the orbit reaches a small invariant neighborhood. The functional
equation makes the formula independent of sufficiently large \(n\).
Using the same \(n\) for two points proves injectivity. Since
\(\chi'(L)=1\) and \(\chi\) has no further zero, we can write \[
\chi(z)=(z-L)e^{B(z)},\qquad B(L)=0
\] with \(B\) holomorphic on \(\mathbb H\). On \(S=Q\cap\mathbb H\) take
\[
\ell(z)=\operatorname{Log}(z-L)+B(z),\qquad \xi(z)=\ell(z)/\mu .
\] The argument of \(z-L\) lies between \(-\pi/2\) and \(\pi/2\). Even
when the arc extends above \(L\), the real part of \(z-L\) remains
nonnegative.

To check for overlaps of translates one must follow the argument through
points outside the cell. Define \[
D_g(z)=\frac{g(z)-L}{z-L}
=\frac1\lambda\int_0^1\frac{du}{L+u(z-L)} .
\] This includes the derivative at \(L\). The integral has strictly
negative imaginary part. Hence \[
\operatorname{Log}D_g(z)+B(g(z))-B(z)=-\mu .
\] Exponentiation establishes the identity modulo \(2\pi i\), and
evaluation at \(L\) fixes the integer. For \(z_0=z\),
\(z_{j+1}=g(z_j)\), start at \(\alpha_0=\arg(z-L)\) and add
\(\arg D_g(z_j)\) at each step. The resulting angles strictly decrease
and \[
\log|z_n-L|+i\alpha_n+B(z_n)=\ell(z)-n\mu .
\]

Suppose \(w,z\in S\) and \(\xi(w)=\xi(z)-n\) with \(n\ge1\) integral.
Exponentiating after multiplying by \(\mu\) gives \(w=z_n\) by
injectivity of \(\chi\). The lifted identity forces \(\alpha_n\) to be
the principal argument at \(w\). But
\(\operatorname{Re}(z_1-L)=\lambda^{-1}\log(|z|/q)\le0\) and
\(-3\pi/2<\alpha_1<\pi/2\). Thus \(\alpha_1\le-\pi/2\). Equality is
necessary, \(n=1\), and \(z\) lies on the arc. Conversely for
\(z=qe^{it}\) with \(0<t<\theta\), \(g(z)=a+it/\lambda\) lies on the
chord below \(L\), and the angular calculation gives equality. This
proves precisely the overlap needed for gluing. Exponentiation alone
would have lost the number of turns.

\subsection{2.3 Closing the cylinder}\label{closing-the-cylinder}

Identify the two edges of the closed cell by \(f\), keeping the two
vertices separate. The quotient \(X\) is a topological sphere. Indeed a
closed disk with two marked boundary points can be obtained from a
square by collapsing its top and bottom separately. Parametrize the
remaining two sides compatibly with \(f\) and extend the boundary
parametrization over the disk. Identifying those sides gives a cylinder
with its two ends collapsed separately. Write \(\pi_Q\) for the
projection and \(P_\pm\) for the vertices on \(X\).

Away from the ends we use interior charts and a seam chart which leaves
the chord side unchanged and pulls the arc side back by the local
inverse of \(f\). The modulus formula for \(f\) places these halves on
opposite sides. At \(P_+\) use \[
\tau(\pi_Q z)=e^{2\pi i\xi(z)},\qquad \tau(P_+)=0.
\] The overlap calculation gives injectivity on the upper quotient.
Since \(B\) is bounded near \(L\) and the argument stays bounded, \[
\operatorname{Im}\xi=-\frac{\theta}{|\mu|^2}\log|z-L|+O(1),
\qquad |\tau|\asymp |z-L|^\kappa .
\] The extension is continuous and injective on a neighborhood of the
vertex, hence open by invariance of domain. It is a compatible chart. At
the lower end take the conjugate of the upper chart at the reflected
point. This verifies that the ends are ordinary points of a compact
Riemann surface.

Genus-zero uniformization \cite{Fo} gives a biholomorphism \(U\) of \(X\)
to the sphere sending \(P_+,P_-,\pi_Q p\) to \(0,\infty,1\). Suppress
the projection in formulas on \(Q\). A logarithm on its convex interior
continues to the open sides since \(U\) is locally finite and nonzero
there. Choose \[
A_0=(2\pi i)^{-1}\log U,\qquad A_0(p)=0.
\] The increment on the chord is a constant integer. Near \(P_+\) write
\(U=\tau H(\tau)\) with \(H(0)\ne0\). On the connected corner, \[
A_0=\xi+(2\pi i)^{-1}\log H(\tau)+k
\] for one integer \(k\). Near this vertex the paired points have equal
\(\tau\) and the \(\xi\) increment is \(+1\). This fixes the sign on the
entire chord. Equal \(U\) values at distinct points occur only on paired
sides, where \(A_0\) separates them. Also \(U(Q)=\mathbb C^\times\),
giving coverage after taking logarithms. The two imaginary limits follow
immediately. With \(\delta=\min(|z-L|,|z-\bar L|)\) differentiation
gives \[
A_0'=\frac{\chi'}{\mu\chi}\left(1+\tau H'(\tau)/H(\tau)\right)
\sim\frac1{\mu(z-L)},\qquad |A_0'|\asymp\delta^{-1}
\] at the upper end, with the absolute estimate also at the lower end.
In the rest of \(Q\) the derivative never vanishes by the local charts.

For real \(p\), conjugation on \(X\) becomes \(w\mapsto1/\bar w\) in the
\(U\) coordinate, as is seen on the three marked points. The real circle
maps onto the unit circle, and the upper component maps to its interior
since it contains \(P_+\). The branch of \(A_0\) on the real segment is
real. It increases since its derivative never vanishes and its increment
is positive.

For comparison with \cite{Kn,TK}, put \(W=\xi(S)+\mathbb Z\). On it
define \[
\rho(\xi(z)+k)=A_0(z)+k.
\] Overlaps on the source are exactly the edge identifications just
proved. The germ relations give open neighborhoods across the seam since
\(f\) matches opposite halves and \(\xi'\) is nonzero. Equal values on
the target force equal \(U\) values and thus identical source points
after translation. Every point of \(\mathbb H\) occurs by exponentiating
into the punctured disk. Hence \(\rho:W\to\mathbb H\) is biholomorphic
and commutes with unit translation. Two such maps differ by an
automorphism of \(\mathbb H\) commuting with that translation. It fixes
infinity and therefore is a real translation. This proves the asserted
identification without a uniqueness assumption on real iteration.

\subsection{2.4 A critical order for the
pre-Schwarzian}\label{a-critical-order-for-the-pre-schwarzian}

\textbf{Theorem~2.2 (\cite[B]{1}).} In the cell class the following are
equivalent.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(A\) is injective on \(Q\).
\item
  \(A=A_0+C\) for a complex constant.
\item
  \(A'\) never vanishes on \(Q\) and \(p_A=A''/A'=O(\delta^{-1})\) at
  both ends.
\item
  \(A'\) never vanishes on \(Q\) and \(p_A=o(\delta^{-1-\kappa})\) at
  both ends.
\end{enumerate}

All approaches within the cell are allowed. Big \(O\) in the last
condition does not suffice (see the borderline example below).

\textbf{Proof, control at the seam.} Interior univalence excludes a
critical point in the interior. If there is one on the chord, use a
local parameter in which the map is a constant plus the \(k\)th power,
\(k\ge2\). Rotate a nearby noncentral chord point in that parameter by
\(2\pi/k\). Its mate either lies in \(Q\), or lies to the left and is
carried inside \(Q\) by \(f\). In the latter case apply the germ
identity to both points, obtaining equal values at distinct points of
\(Q\) again. A critical point on the arc pulls back to the chord.

In the interior the second coefficient bound for a normalized univalent
function \cite{Du} gives \(|p_A|\le4/\operatorname{dist}(z,\partial Q)\).
For a chord point \(w=a+iy\) put \(s=d-|y|\). The margins \[
q-|w|=\frac{s(d+|y|)}{q+|w|},\qquad
\operatorname{Re}f(w)-a=q(\cos(\lambda y)-\cos\theta)
\] are comparable to \(s\), the second by its simple zeros at the
endpoints. On \(D(w,cs)\) for sufficiently small fixed \(c\), both
margins remain bounded below by a positive multiple of \(s\). Extend
\(p_A\) on the left by \[
p_A(f(z))f'(z)+\lambda .
\] This follows by differentiating the unit increment twice. On the left
\(q-|f(z)|\asymp a-\operatorname{Re}z\), so on both halves the bound is
\(C/|\operatorname{Re}z-a|\). Its square root is integrable with area
integral \(O(s^{3/2})\). The submean inequality for the square root of
the modulus bounds \(|p_A|\) on the half-radius disk by \(C/s\). Local
inverses of \(f\) transfer this estimate to disks of comparable radii on
the arc, since \(f'\) is nonzero along the compact closed chord. For
interior points whose distance to the boundary is less than a
sufficiently small multiple of \(\delta\), the nearest point lies on an
open edge with \(s\asymp\delta\). The remaining points already have the
desired bound. This proves 1 implies 3, which implies 4.

\textbf{Proof, removal at the ends.} Under 4 set \[
D_A=\frac{p_A-p_{A_0}}{A_0'} .
\] The same transformation law cancels the additive \(\lambda\), and the
denominator cancels \(f'\). Thus \(D_A\) descends to the punctured
sphere. At \(P_+\), \(\tau D_A=o(1)\), so the product extends with a
zero and \(D_A\) itself is removable. Reflection of the chart gives the
argument at \(P_-\) without assuming any symmetry of \(A\). The compact
sphere forces \(D_A=C_0\). Integration gives \(A'=C_1 e^{C_0 A_0}A_0'\)
with \(C_1\ne0\). If \(C_0\ne0\), the unit increment would be \[
(C_1/C_0)(e^{C_0}-1)e^{C_0A_0(z)}.
\] This is zero or varies along the chord. Hence \(C_0=0\) and the
increment forces \(C_1=1\). This proves 2, and 2 implies 1. The
normalization now proves uniqueness in Theorem~2.1.~\(\square\)

\textbf{The borderline example.} Take \[
\Phi(w)=\frac1{2\pi i}\sum_{n\ge1}\frac{w^n}{n\,n!},
\qquad A=A_0+\Phi(U)-\Phi(1).
\] The series is entire and \(2\pi i w\Phi'(w)=e^w-1\). The increment
survives and \(A'=A_0'e^U\) is nonzero. Now \(D_A=2\pi i U\) has a
simple pole at the lower end. There
\(|U'|=2\pi |U A_0'|\asymp\delta^{-1-\kappa}\), whereas at the upper end
it is \(O(\delta^{\kappa-1})\). Thus \(p_A=p_{A_0}+U'\) has precisely
the forbidden order at one end. The nonconstant difference rules out
injectivity. This example concerns the complex class. It need not
satisfy a real symmetry condition.

\subsection{2.5 Real continuation and a moving
cell}\label{real-continuation-and-a-moving-cell}

The primary real segment is \([a,q]\) with \(q=f(a)\). Its forward
translates cover \([a,\infty)\) since the increasing orbit is unbounded
in the absence of a real fixed point. For a point below \(a\), iterate
forward until first reaching \(a\) or above. That first point is below
\(q\). This rule continues the Abel coordinate to every real point.
Increment identities of germs give agreement near a boundary between
choices of iterate. Every transport has positive derivative, so the real
derivative stays positive. Translate the resulting function to have
\(A_b(1)=0\) and put \(K_b=A_b^{-1}\). We call this normalized inverse
\emph{Kneser tetration} at base \(b\). In fact \(a<0\) and \(q<1\) when
\(\theta>\pi/2\), equivalently \(b>e^{\pi/2}\). In this range evaluation
at \(1\) on the initial cell would be meaningless.

\textbf{Theorem~2.3 (\cite[D]{1}).} The families \(A_b(y)\) and
\(K_b(t)\) are jointly real analytic on \((\eta,\infty)\times\mathbb R\)
and \((\eta,\infty)\times(-2,\infty)\) respectively.

\textbf{Proof.} We give the deformation argument because pointwise
analyticity in the height would not justify continuation of a pair
identity in the base. Work near \(\theta_0\in(0,\pi)\), in coordinates
\(\zeta=(z-a)/d\). The chord is fixed from \(-i\) to \(i\), and its
partner is obtained by \[
G_\theta(\zeta)=\frac{\exp(\theta\zeta)-\cos\theta}{\sin\theta}.
\] Write \(G_0\) for \(G_{\theta_0}\). The reference arc has a
neighborhood with a single inverse branch since \(\theta_0<\pi\). There
\(M_\theta=G_\theta G_0^{-1}\), with composition understood, fixes both
vertices. Choose \(\psi\) with support in the inverse-branch
neighborhood. Require \(\psi=0\) locally along the open chord and
\(\psi=1\) locally along the open arc. It can vanish around any one
specified interior point. A smooth cutoff of the distance to the chord
divided by the sum of distances to the two sides, localized near the
arc, gives \[
|\nabla\psi|\le C/\operatorname{dist}(\zeta,\{-i,i\})
\] almost everywhere by transversality. Every Taylor coefficient of
\(M_\theta-\mathrm{id}\) vanishes at both vertices and is bounded near
them by its \(C^1\) norm times the distance. The product rule therefore
gives convergence of the parameter series for \[
\Lambda_\theta=\mathrm{id}+\psi(M_\theta-\mathrm{id})
\] in \(W^{1,\infty}\), using a slightly smaller neighborhood for the
cutoff. Convexity of the reference cell makes the perturbation Lipschitz
with constant less than one for sufficiently close parameters. The
boundary correspondence and the Jordan curve theorem give a bi-Lipschitz
map onto the moving cell.

In the seam chart the descended map is locally the identity. At the two
isolated vertices it extends quasiconformally by removability for
quasiconformal homeomorphisms. Normalize the uniformizers at the two
vertices and the real seam point to \(0,\infty,1\). In the fixed
uniformized plane the Beltrami coefficient of the resulting map is the
pullback of
\(\partial_{\bar\zeta}\Lambda_\theta/\partial_\zeta\Lambda_\theta\) by a
fixed conformal chart off the seam, including the usual unimodular
derivative factor. The seam has area zero. The denominator stays near
one in \(L^\infty\), so this is a real analytic family in that Banach
space, zero at the reference parameter.

Complexify its power series on a smaller parameter disk of norm strictly
below one. The normalized solution theorem of Ahlfors and Bers \cite[Theorem~11]{AB} gives holomorphic dependence locally uniformly in the
spatial variable. In the chosen fixed neighborhood and the chord chart
the coefficient vanishes for real parameters and hence also after
complexification. There the solution is holomorphic in space as well, so
separate holomorphy gives joint holomorphy. Taking the logarithmic
derivative of the uniformizer and undoing the scaling gives joint real
analyticity of \(A_b'\) there. Transfer this statement by a fixed finite
iterate locally at any real point, using the chord chart if it lands on
the seam. Integrating from \(1\) to \(y\) preserves local analytic
dependence by a finite cover of that compact segment. The analytic
inverse function theorem applies since \(A_b'>0\).~\(\square\)

\subsection{2.6 Estimating the residual
scale}\label{estimating-the-residual-scale}

\textbf{Theorem~2.4 (\cite[E]{1}).} Write \(B_b=qA_b'(0)\) and
\(v(b)=K_b'(1)\). As \(b\to\infty\), \[
R\sim\log\lambda,\qquad R^{-2}\lesssim B_b\lesssim1,\qquad
v(b)=\frac{b\lambda R}{B_b}.\tag{2.1}\label{eq:2.1}
\] Here \(\lesssim\) permits a constant independent of large \(b\). In
particular \[
b\log b\log\log b\lesssim v(b)
\lesssim b\log b(\log\log b)^3 .
\]

\textbf{Proof.} Put \(c=-\cos\theta\). Then \(c\to1\),
\(q=e^{-cR}=R/\lambda\) and \(\log\lambda=\log R+cR\). On rescaling by
\(q\), the interior is \(|\zeta|<1\), \(\operatorname{Re}\zeta>-c\).
Define \[
F(\zeta)=e^{R(\zeta+c)},\qquad
D(\zeta)=A_b(q\zeta)-A_b(0).
\] The function \(D\) vanishes at zero and has derivative \(B_b\) there.
On \(|\zeta|<c\) apply the growth theorem \cite{Du} to \(D(cz)/(cB_b)\)
at \(z=1/2\). It gives \(2cB_b/9\le D(c/2)<1\), where the last
inequality uses \(qc/2<1\) and the unit increment from \(0\) to \(1\).

For the opposite bound let \(\epsilon=1/(4R)\). On the disk of radius
\(2\epsilon\) about \(-c\) continue \(D\) to the left by
\(D(F(\zeta))-1\). Its right half lies inside the cell since
\(1-c^2=\theta^2/R^2>4\epsilon^2\). The left half maps injectively
inside the cell with positive real part since \(|\arg F|<1/2\) there.
The right half has negative real part. Thus these halves have disjoint
images in the quotient, and the diameter gives a single seam segment.
Exponentiating the continued Abel function identifies this chart with
part of the uniformized sphere, proving univalence on the full disk.

Write \(p_\pm=-c\pm\epsilon\) and \(y=F(p_-)=e^{-1/4}\). Growth and
derivative distortion on the disk about zero of radius \(c\) give \[
|D(y)|\lesssim B_b,\quad |D(p_+)|\lesssim B_b\epsilon^{-2},
\quad |D'(p_+)|\lesssim B_b\epsilon^{-3}.
\] On the segment from \(p_-\) to \(p_+\), distortion on the seam disk
bounds the derivative by a fixed multiple of \(|D'(p_+)|\), since both
endpoints are at half radius. The continued value at \(p_-\) is
\(D(y)-1\). Integration and the triangle inequality give \[
1\le |D(y)|+|D(p_+)|+C\epsilon|D'(p_+)|
\lesssim B_b\epsilon^{-2}.
\] Finally the differentiated recurrence at zero and one gives \[
 A_b'(0)=\lambda A_b'(1)=b\lambda^2 A_b'(b),
 \qquad v(b)=1/A_b'(b).
\] Substitution of \(q=R/\lambda\) proves the formula.~\(\square\)

The bounds have different origins. The interior growth theorem bounds
how large a derivative can be when a point at half radius has bounded
image. The lower bound uses an entire unit of change across the seam.
Losing two powers of \(R\) in the second argument still leaves enough
precision to test all integer pairs.

\section{3. From a height perturbation to a vector
field}\label{from-a-height-perturbation-to-a-vector-field}

\subsection{3.1 Local hypotheses and the logarithmic
derivative}\label{local-hypotheses-and-the-logarithmic-derivative}

Take a nonempty open interval \(I\subset(1,\infty)\). As in \cite{2},
require a smooth real function in a neighborhood of
\(I\times\{1,2,\ldots\}\) satisfying the height recurrence as germs at
those heights. No extension to height zero is required. The height-one
derivative \(v\) may have either sign but cannot vanish. This permits
two different existence arguments. For \(x>\eta\) one can reparametrize
a global real coordinate as in Section~1. On any \(I\) one can simply
prescribe \[
K(x,1+u)=x+u v(x),\qquad |u|<1/3,
\] and use the recurrence successively on the disjoint strips. This
realizes every smooth nonvanishing speed for the local problem, even
where the global Abel equation is obstructed by a fixed point.

The derivative below is the local version of left logarithmic
differentiation \cite[§5.1]{KM}. Inverting the unperturbed height map
gives the sign used here. Instead solving
\(K(x_\epsilon,n+\epsilon)=T_n(x)\) would give the negative. Fixing the
output of the unperturbed map and varying both arguments has to be
distinguished from transporting the new output back by the old inverse.

For the rest of the calculation write \(x\) for the base, \(K(x,t)\) for
an interpolation, and \(T_n(x)=K(x,n)\) with \(T_1(x)=x\). Set
\(h_n=\partial_tK(x,n)\) and assume \(h_1=v\) is nowhere zero. The
integer tower obeys
\[
T_{n+1}=x^{T_n},\quad
T_{n+1}'=T_{n+1}(T_n/x+T_n'\log x),\quad
h_{n+1}=T_{n+1}\log x\,h_n .
\]

On \(x>1\) the first derivative \(T_n'\) is positive by induction. To
compare a height perturbation with a change of base, solve
\[
T_n(x_\epsilon)=K(x,n+\epsilon),\qquad x_0=x.
\]

Implicit differentiation gives \(x'_0=h_n/T_n'\). The field is
consequently
\[
X_n=v w_n\partial_x,\qquad
w_n=\frac{h_n}{v T_n'},\qquad
w_{n+1}=w_n\frac{T_n'\log x}{T_n/x+T_n'\log x}.
\]

The factor \(T_n'\) changes with \(n\). Omitting it would give a
different sequence of fields. Each ratio \(w_{n+1}/w_n\) is strictly
between zero and one. This pointwise inequality alone gives no
derivative sign for a ratio, a stronger fact used in \cite{2}.

For \(L=\log x\) we get \(w_1=1\), \(w_2=L/(1+L)\) and
\(w_2'=1/[x(1+L)^2]\). Already the first pair exhibits the interaction
between an elementary coordinate and an unknown speed.

\subsection{3.2 A sum in place of a tower
derivative}\label{a-sum-in-place-of-a-tower-derivative}

The base derivative calculation is related to Pow \cite[§3.2]{Po}. An
earlier discussion of both derivatives occurs in Ueda \cite{U}, a
withdrawn preprint. We need only differentiation of the recurrence and
use no uniqueness assertion from that work. Set \[
a_0=1,\qquad a_n=\frac1{L^n\prod_{k=1}^{n-1}T_k},\qquad
S_n=\sum_{k=0}^{n-1}a_k,\qquad L=\log x.
\] The empty product is one. For \(D_n=h_n/v\) and \(B_n=T_n'\) the two
derivative recurrences imply \[
D_n=\frac{L^{n-1}}x\prod_{k=1}^n T_k,\qquad
\frac{B_{n+1}}{D_{n+1}}-\frac{B_n}{D_n}
=\frac{T_n}{xLD_n}=a_n .
\] Since \(D_1=B_1=1\), telescoping gives \[
 w_n=\frac{1}{S_n},\qquad X_n=\frac{v}{S_n}\partial_x .\tag{3.1}\label{eq:3.1}
\]

This decomposition separates the amplification common to both
derivatives from the sum of the extra contributions made by changing the
base at each level.

\textbf{Lemma~3.1 (\cite{2}, strict ratio derivative).} For \(i<j\),
define \[
z_{ij}=1-\frac{w_j}{w_i}=1-\frac{S_i}{S_j}.
\] Then \(0<z_{ij}<1\) and \(z_{ij}'<0\) everywhere on \((1,\infty)\).

\textbf{Proof.} Each \(a_k\) is positive. For \(r\ge i\), \[
\frac{S_i}{a_r}=\sum_{m=0}^{i-1}
L^{r-m}\prod_{k=\max(1,m)}^{r-1}T_k .
\] Every summand has strictly positive derivative, including the empty
product case because \(r-m>0\). Hence
\(S_j/S_i=1+\sum_{r=i}^{j-1}a_r/S_i\) has negative derivative. Taking
the reciprocal and subtracting from one proves the assertion.~\(\square\)

For later use, as \(x\to\infty\) with fixed \(i<j\), we have \[
S_i\to1,\qquad z_{ij}\sim a_i,\qquad
\limsup\frac{z_{ij}(x^2)}{z_{ij}(x)}\le 2^{-i}.
\] Indeed \(a_{k+1}/a_k=1/(LT_k)\) for \(k\ge1\). The finite tail begins
with \(a_i\) and \(S_j\to1\). Replacing \(x\) by \(x^2\) doubles \(L\)
and increases all towers. For \(i\ge2\) the extra factor \(T_1\) alone
improves the bound on \(a_i(x^2)/a_i(x)\) to \(2^{-i}/x\). This estimate
concerns variation in the base. Section~7 considers variation in height
with the base confined to a compact interval.

\section{4. The exceptional-pair
test}\label{the-exceptional-pair-test}

\subsection{4.1 Straightening one
field}\label{straightening-one-field}

\textbf{Definition~A (exceptional pair).} For \(1\le i<j\) the pair
\((i,j)\) is \emph{finite} or \emph{exceptional} on \(I\) if the real
Lie algebra generated by \(X_i,X_j\) on \(I\) has finite dimension.
Otherwise it is \emph{infinite}. Only real linear combinations and
finite iterated brackets are used. The dimension refers to vector fields
on the interval, before evaluating at any one point.

Write \(W=w_iw_j'-w_jw_i'\) for \(i<j\). Expanding the bracket in \eqref{eq:3.1}
gives
\[
[X_i,X_j]=v^2W\partial_x .
\]

The two terms containing \(v'\) cancel. By Lemma~3.1 of this survey,
\(h=w_j/w_i=1-z_{ij}\) satisfies \(h'>0\), so \(W=w_i^2h'\) is nonzero
throughout \(I\). Choose \(s\) with \(\partial_s=X_i\). The other field
is \(h\partial_s\) and \(h_s=vW/w_i\).

\textbf{Proposition~4.1 (\cite{2}, quadratic test).} On an interval where
\(h_s\ne0\), if \(h_s^2=A+Bh+Ch^2\) with real constants, the Lie algebra
generated over the reals by \(\partial_s\) and \(h\partial_s\) has
dimension at most three. Conversely, finite dimension implies such a
quadratic identity.

\textbf{Proof.} Differentiation gives \(h_{ss}=B/2+Ch\). The span of
\(1,h,h_s\) is closed under the coefficient bracket \([f,g]=fg_s-gf_s\),
since
\[
[1,h]=h_s,\quad [1,h_s]=B/2+Ch,\quad
[h,h_s]=-A-Bh/2 .
\]

The two generators belong to this span.

There is also an elementary converse. A finite-dimensional Lie algebra
of smooth vector fields on an interval containing \(\partial_s\) has a
coefficient space stable under differentiation. Cayley--Hamilton gives a
common constant-coefficient ordinary differential equation. Hence its
members are analytic. At any chosen point take the maximum order \(k\)
of a nonzero coefficient vanishing there. Such a coefficient is supplied
by subtracting a constant from \(h\), and uniqueness for the common
differential equation bounds the order. If \(k>2\), a coefficient \(f\)
of that order and its derivative have bracket \(ff''-(f')^2\) of order
\(2k-2>k\), since a leading term \(a(s-s_0)^k\) contributes
\(-ka^2(s-s_0)^{2k-2}\). This contradicts maximality. Thus the two-jet
map is injective and the dimension is at most three.

If \(h_s\) is affine in \(h\) the desired quadratic follows. Otherwise
\(1,h,h_s\) are a basis. Write \(h_{ss}=a+bh+ch_s\) and
\(hh_{ss}-h_s^2=d+eh+fh_s\). Differentiate the second identity.
Substitution of the first gives
\[
c(d+eh+fh_s)-a h_s=e h_s+f(a+bh+ch_s).
\]

Independence gives \(e=-a\), \(cd=fa\), \(ce=fb\). If \(c\ne0\), the
equations imply \(d=fa/c\), \(a=-fb/c\). Substitution into the second
bracket identity yields
\[
h_s^2=b(h-f/c)^2+c(h-f/c)h_s.
\]

On each interval where \(h\ne f/c\), the quotient \(h_s/(h-f/c)\) is a
root of a fixed quadratic, hence constant. Analytic continuation
contradicts independence. Thus \(c=0\), and integrating \(2h_sh_{ss}\)
gives the claimed quadratic.~\(\square\)

Returning to the base variable, define the \emph{exceptional space} for
the pair by the right-hand side below. The criterion is membership of
the squared speed in that space,
\[
v^2\in\mathcal E_{ij}=
\frac{1}{W^2}\operatorname{span}_{\mathbb R}\{w_i^2,w_iw_j,w_j^2\}.
\]

For \((1,2)\) this means \(v^2=x^2(1+L)^4 Q(L/(1+L))\) for a polynomial
\(Q\) of degree at most two. The analytic bounds of Section~2 exclude
this explicitly. If \(Q\) has vanishing order \(k=0,1,2\) at one, then
as \(x\to\infty\) we have \(L/(1+L)\to1\) and a positive speed
satisfying the identity would have size comparable to \(x L^{2-k/2}\).
For Kneser tetration the squared identity extends from the observation
interval to the whole ray by Theorem~2.3. The first two cases exceed the
upper bound and the last falls below the lower bound. The zero
polynomial violates nondegeneracy. We next derive the test that handles
all pairs at once.

\subsection{4.2 The dimension inside the quadratic
locus}\label{the-dimension-inside-the-quadratic-locus}

The proof above is a version of the direct argument in \cite[Appendix]{2}. It gives a global test on a connected interval. Indeed
\(ds/dx=1/(vw_i)\) has fixed sign and defines a single coordinate with
interval image. The order argument uses the common linear differential
equation at an arbitrary point, so any coefficient with zero two-jet is
identically zero. If the dimension is three and \(h_s\) is independent
of \(1,h\), the constants obtained by writing brackets in that basis are
constants on this entire interval.

The dimension bound accords with the local classification of transitive
algebras on a curve, discussed by Eastwood and Slovák \cite{ES}. Here
transitivity comes for free from \(X_i\). In contrast, growth questions
for generic pairs of vector fields \cite{KK} allow much more independent
variation than these tower ratios. A generic statement could not decide
anything about a specified countable collection of Kneser pairs.

Write \(\omega_{ij}=w_i z_{ij}'=-W/w_i\) and let \(\mathbb R_2[Z]\)
denote the polynomials of degree at most two. The test is \[
v^2\omega_{ij}^2=P(z_{ij}),\qquad P\in\mathbb R_2[Z].\tag{4.1}\label{eq:4.1}
\] In \eqref{eq:4.1} the substitution \(z=1-h\) preserves degree. Since \(z\) is
a coordinate, \(P\) is unique whenever it exists and is strictly
positive on \(z(I)\). It need not be positive on the whole line. The
dimension is two exactly when \(P\) is the square of a real affine
function. In one direction \(h_s\) is then that affine function of \(z\)
up to a fixed sign. In the other direction a two-dimensional algebra
makes \(h_s\) a real linear combination of \(1\) and \(h\). The two
generators are independent by strict monotonicity. All other admissible
quadratics give dimension three.

For \((1,2)\) put \(z=(1+L)^{-1}\), so \(-\omega_{12}=z^2/x\). Three
choices illustrate the distinctions.

\begin{center}\begin{tabular}{@{}lcc@{}}\toprule
Speed \(v\) & \(v^2\omega_{12}^2\) & Dimension \\
\midrule
\(x(1+L)^2\) & \(1\) & \(2\) \\
\(x(1+L)^{3/2}\) & \(z\) & \(3\) \\
\(x(1+L)\) & \(z^2\) & \(2\) \\
\bottomrule\end{tabular}\end{center}

For the middle row \(z_s=-\sqrt z\) and \(z_{ss}=1/2\). Thus \(z\) is
quadratic in the straightened coordinate and the generated algebra
contains the constant, linear and quadratic polynomial fields. For the
last row \(z_s=-z\), which closes with the constant field after just one
bracket.

\subsection{4.3 A time integral that tests every
pair}\label{a-time-integral-that-tests-every-pair}

The speed may be difficult to estimate pointwise. Measure instead the
time needed for the first field to carry \(x\) to \(x^2\), \[
J(x)=\int_x^{x^2}\frac{du}{v(u)}.\tag{4.2}\label{eq:4.2}
\]

\textbf{Theorem~4.2 (\cite[Theorem~4]{2}).} Suppose \(v\) is positive and
real analytic on \((b_0,\infty)\) with \(b_0\ge1\). Assume \(J(x)\to0\)
while \(\sqrt{\log x}\,J(x)\to\infty\). No nonempty open subinterval of
the ray admits a finite pair.

\textbf{Proof.} A finite pair on one interval supplies a polynomial
identity which extends to the entire ray by real analyticity. In
particular \(P(s)>0\) for small positive \(s\) and \[
P(s)\sim d s^m,\qquad d>0,\qquad m\in\{0,1,2\}.
\] Set \(z=z_{ij}\). Substituting \(s=z(u)\) reverses the limits and
gives \[
J(x)=\int_{z(x^2)}^{z(x)}\frac{w_i(z^{-1}(s))}{\sqrt{P(s)}}\,ds
\sim\frac1{\sqrt d}\int_{z(x^2)}^{z(x)}s^{-m/2}\,ds.
\] The comparison is relative and uniform on the integration interval
because \(u\ge x\) and \(s\le z(x)\to0\). For \(m=0,1\) the last
integral is \(O(\sqrt{z(x)})=O((\log x)^{-1/2})\). For \(m=2\) it is
\(\log(z(x)/z(x^2))\) before the constant factor. Lemma~3.1 and the
estimates following it give a lower limit at least \(\log 2\). Both
alternatives contradict the assumptions.~\(\square\)

The two excluded boundaries occur in the table. Substitution
\(r=1+\log u\) gives for the middle row \[
J(x)=2((1+L)^{-1/2}-(1+2L)^{-1/2})
\sim(2-\sqrt2)L^{-1/2}.
\] For the last row \(J(x)=\log((1+2L)/(1+L))\to\log2\). Also the
analytic continuation step is indispensable for such a local conclusion.
On a bounded subinterval one can impose a row of the table by a smooth
cutoff and keep an arbitrarily prescribed positive tail.

\textbf{Corollary~4.3 (\cite[Theorem~5]{2}).} For Kneser tetration on any
open subinterval of \((\eta,\infty)\) every two distinct positive
integer heights generate an infinite-dimensional Lie algebra.

\textbf{Proof.} By Theorems~2.3 and 2.4 the speed is positive and
analytic, with \[
x\log x=o(v(x)),\qquad v(x)=o(x(\log x)^{3/2}).
\] The first estimate compares \(J\) with \(o(1)\) times \(\log 2\). For
any \(M>0\) the second eventually gives \[
J(x)\ge M\int_x^{x^2}\frac{du}{u(\log u)^{3/2}}
=M(2-\sqrt2)/\sqrt{\log x}.
\] Apply Theorem~4.2.~\(\square\)

For the canonical speed, \eqref{eq:2.1} and the bounds in Theorem~2.4 give more
explicitly \[
 (\log\log x)^{-3}\lesssim J(x)\lesssim(\log\log x)^{-1}.
\] Indeed \(\log\log u\) differs from \(\log\log x\) by at most
\(\log 2\) throughout \eqref{eq:4.2}, and the integral of \(1/(u\log u)\) there
is \(\log 2\). Both bounds lie strictly between the boundary scales
above in asymptotic order.

Only the asymptotic window matters. No derivative with respect to the
base of the error in Theorem~2.4 has been taken. Conversely, the time
test says nothing about which of two nonexceptional speeds is the Kneser
speed. Its purpose is exclusion.

\subsection{4.4 A second check from the classical normal
forms}\label{a-second-check-from-the-classical-normal-forms}

One can verify the necessity of the quadratic condition by reading the
coefficient functions in \cite[Theorems~2--3]{ES}. The coordinate
matters. The straightened first field must remain \(\partial_s\). For
example, a change from an exponential basis to a polynomial basis by
exponentiating \(s\) also changes the first field. In a basis containing
the constant function, the three-dimensional alternatives can be checked
explicitly.

For \(h=a+bs+cs^2\), \[
 h_s^2=b^2+4c(h-a).
\] For \(h=a+b e^{\lambda s}+c e^{-\lambda s}\), \[
 h_s^2=\lambda^2((h-a)^2-4bc).
\] For \(h=a+b\cos(\lambda s)+c\sin(\lambda s)\), \[
 h_s^2=\lambda^2(b^2+c^2-(h-a)^2).
\] Linear and single-exponential subcases also give the two-dimensional
possibilities. These identities explain why degree two occurs even when
the coefficients themselves are transcendental functions of \(s\). They
also locate the signs. A quadratic with negative leading coefficient can
be positive on the entire observation interval if the observed values
lie between its two roots.

Conversely the equation \(h_{ss}=B/2+Ch\) from Proposition~4.1
integrates to the polynomial form for \(C=0\), the exponential form
after shifting \(h\) by \(B/(2C)\) for \(C>0\), and the trigonometric
form after the same shift for \(C<0\). The original first integral
imposes the displayed constant relation in each case. The strict
inequality \(h_s\ne0\) requires restriction to a monotonicity interval
whenever a turning point is present. This recovers the relevant portion
of the classical classification by a calculation on the actual interval
of the pair.

\section{5. A finite relation among many
heights}\label{a-finite-relation-among-many-heights}

\subsection{5.1 From pairwise intersections to a
kernel}\label{from-pairwise-intersections-to-a-kernel}

Suppose \(v^2\) belongs to two distinct spaces \(\mathcal E_{ij}\). This
gives a relation supported on two pairs. It would be enough to exclude
such relations to prove uniqueness of an exceptional pair, as in
\cite{2}. Pairwise separation is weaker than directness of the whole sum.
For example, the three spans of \((1,0)\), \((0,1)\) and \((1,1)\) have
pairwise zero intersections although their sum has dimension two. We
follow the stronger result of \cite{4}, giving a proof using a valuation
with a free residual coordinate at the last adjacent pair.

Fix \(x_0\in I\). At \(t_0=z_{ij}(x_0)\) allow a real meromorphic germ
\(f(t)\) algebraic over \(\mathbb R(t)\). It is a quotient of real
analytic germs with a nonzero denominator germ, possibly with a pole.
One branch has to be meromorphic at the marked point. Lemma~3.1 makes
substitution injective. Consider finite sums \[
\Psi(f)=\sum_{i<j,\ p\in\mathbb Q_{>0}}
 f_{ij,p}(z_{ij})(-\omega_{ij})^{-p}.
\] The positive branch specifies the power. For integral \(p\) this
multiplies the signed convention of the appendix by \((-1)^p\) in the
corresponding slot. Repeated slots are combined before asking for a
relation.

Set \(q_0(t)=1+t-t^2\) and \[
A_{rs}(t)=\frac{t^{2s}(1-t)^{r-s}}{q_0(t)^s},
\qquad B_{rs}(t)=t^{2s-r}(1-t)^r.
\] Use positive powers of the positive factors on \((0,1)\), including
reciprocals when an exponent is negative. Denote by \(e_{rs}\) the
vector with entries \(A_{rs}\) in \((1,2,r)\) and \(-B_{rs}\) in
\((2,3,s)\), all others zero.

\textbf{Theorem~5.1 (\cite[A, B and E]{4}).} With algebraic coefficients
the vectors \(e_{rs}\), \(r,s\in\mathbb Q_{>0}\), form a real basis of
the kernel. With rational functions as coefficients only positive
integer indices occur. With polynomials the kernel vanishes. If only
integer powers are allowed, all algebraic relations already have
rational coefficients. For powers \(1,\ldots,P\) and heights
\(1,\ldots,N\) with \(N\ge3\) the algebraic kernel therefore has
dimension \(P^2\).

The coefficient restriction is substantial. With arbitrary analytic
germs, choose any two slots and a common analytic target. Multiply it by
the required positive power of \(-\omega\) and compose with the local
inverse of \(z\) separately in each slot. Opposite signs give a
relation. Algebraicity prevents this elementary use of unrestricted
local inverses.

\subsection{5.2 Why substitutions by independent variables are
legitimate}\label{why-substitutions-by-independent-variables-are-legitimate}

We will calculate in \(\mathbb C(a_1,\ldots,a_n)\). The \(a_k\) are
functions of one variable. They nevertheless serve as independent
indeterminates for polynomial identities. To see this, first note \[
\mathbb C(a_1,\ldots,a_n)=
\mathbb C(L,T_1,\ldots,T_{n-1}),
\] since \(L=1/a_1\) and \(T_k=a_k/(La_{k+1})\). For each fixed \(k\),
\(T_k\) grows faster than every fixed power of the preceding largest
variable, starting with \(T_1=e^L\). In a finite polynomial in these
variables order monomials lexicographically by exponents from the
largest tower down to \(L\). Ratios of lower monomials to the largest
tend to zero. Indeed at the highest index of disagreement a negative
power dominates every product of lower variables, each bounded by a
fixed power of the largest lower variable. A polynomial identity of
germs extends along the ray by analyticity and contradicts this
dominance. The equality of fields now gives independence of the \(n\)
generators on the left.

Let \(\mathcal D=xL\,d/dx\) and define \[
c_0=0,\qquad c_n=n+\sum_{k=1}^{n-1}S_k/a_k,\qquad
M_n=\sum_{k=0}^{n-1}c_k a_k,
\] \[
\beta_n=M_n/S_n,\qquad \Delta_n=c_n S_n-M_n .
\] These quantities obey \[
\mathcal D\log T_n=S_n/a_n,\qquad \mathcal D a_n=-c_n a_n,
\qquad \mathcal D S_n=-M_n .
\] For the first identity the initial value is \(L\). Differentiating
\(LT_n\) gives \(LT_n(1+S_n/a_n)=S_{n+1}/a_{n+1}\). The other two
identities follow by logarithmic differentiation and addition.
Subtraction gives \[
 c_n-c_{n-1}=S_n/a_{n-1},\quad \Delta_1=1,\quad
 \Delta_n=\Delta_{n-1}+S_n^2/a_{n-1}\quad(n\ge2).
\] For arbitrary positive substitutions the mean \(\beta_n\) increases
strictly with \(n\), because the new value \(c_n\) exceeds every
previous one. Differentiating \(1-S_i/S_j\) gives the useful pole
formula \[
(-\omega_{ij})^{-1}=\frac{xL S_j^2}{M_j-\beta_i S_j}.\tag{5.1}\label{eq:5.1}
\] The key feature is triangular dependence. The coefficient \(c_n\)
does not involve \(a_n\). Differentiation has introduced only a linear
expression in the last variable in the denominator.

\subsection{5.3 A test for
cancellation}\label{a-test-for-cancellation}

For a rational function field, take order along a monic irreducible
polynomial in one variable over the field of the others. Normalize its
order to one. Extend this valuation to a common finite algebraic field
containing all terms under consideration. We use the valuation extension
theorem \cite{Val}. For clarity, one can take the integral closure of the
localized polynomial ring in the finite extension and localize at a
prime above its maximal ideal. This is a discrete valuation ring since
the extension is finite separable in characteristic zero and the
original ring is a discrete valuation ring. Dividing the resulting order
by the ramification index preserves the normalization.

If \(t\) has order zero and its residue is transcendental over
\(\mathbb C\), every nonzero element of \(\mathbb C(t)\) has order zero.
The same holds for a nonzero element algebraic over this field. Indeed
in its minimal polynomial the constant and leading coefficients are
units. A positive order would make the constant term uniquely smallest,
a negative order would do the same for the leading term. A sum with a
unique least order cannot vanish, as division by that term and reduction
would give \(1=0\). A rational power of a multiplier has order its
exponent times the order of the multiplier, by raising to a common
denominator. None of these arguments requires analytic continuation of
the selected real branch to a nonreal point.

\subsection{5.4 Eliminating a nonadjacent top
pair}\label{eliminating-a-nonadjacent-top-pair}

Let \(n+1\ge3\) be the greatest height present. Write \[
K=\mathbb C(a_1,\ldots,a_{n-1}),\qquad W=S_n+a_n,\qquad
\tau_i=\Delta_n/(c_n-\beta_i).
\] In this section \(W\) denotes an indeterminate, unrelated to the
bracket in Section~4. Since \(M_{n+1}=c_nW-\Delta_n\), \[
(-\omega_{i,n+1})^{-1}
=\frac{xL W^2}{(c_n-\beta_i)(W-\tau_i)}.
\] At positive specializations \(0<\tau_1<\cdots<\tau_n=S_n\). For
\(i<n\) we need \(\tau_i/S_k\) to be nonconstant for every \(k\le n\).
Put \(u=a_{n-1}\), \(A=S_{n-1}\), \(D=\Delta_{n-1}\). Then \[
\tau_i=\frac{D+(A+u)^2/u}{c_{n-1}+1+A/u-\beta_i}.
\] With lower variables fixed and positive, this grows linearly as
\(u\to\infty\), while \(S_k\) is fixed for \(k<n\). For \(k=n\) the
ratio stays strictly below one and tends to one as \(u\downarrow0\).
This proves the assertion.

At \(W-\tau_i\) the residues of all top coordinates \(1-S_k/W\) are
therefore transcendental over the algebraically closed constants. Lower
coordinates remain nonconstant elements of \(K\). All nonzero
substituted coefficients are units. For \(n\ge3\) the factor
\(xL=a_1/a_2\) is in \(K\). For \(n=2\) it is \(a_1/(W-S_2)\), still a
unit at \(\tau_1\). For \(n=2\) this check also applies to the lower
pair \((1,2)\) in \eqref{eq:5.1}, whose remaining factor
\(S_2^2/(M_2-\beta_1S_2)\) belongs to \(K^\times\). Lower reciprocals
are regular there, as are the other top reciprocals. The largest
exponent for this particular \(i\) gives the unique lowest order. Hence
no such slot can occur. In particular this argument already disposes of
\((1,3)\).

\subsection{5.5 The adjacent pair and a change of
indeterminate}\label{the-adjacent-pair-and-a-change-of-indeterminate}

At \(W=S_n\) the remaining top coordinate becomes zero. Its coefficient
might then have any order. For \(n\ge3\) instead take \(z=1-S_n/W\) as a
free variable over \(K\). The formula becomes \[
(-\omega_{n,n+1})^{-1}=\frac{V}{z(1-z)},\qquad
V=\frac{xL\,u(A+u)^2}{G(u)},\quad G(u)=(A+u)^2+Du .
\] We show that \(G\) is irreducible over
\(K_0=\mathbb C(a_1,\ldots,a_{n-2})\). Its discriminant is \(D(D+4A)\).
Set \(v_0=a_{n-2}\), \(H=S_{n-2}\) and \(E=\Delta_{n-2}\). Then
\(A=H+v_0\) and \(D=E+(H+v_0)^2/v_0\). With \(P(v_0)=(H+v_0)^2+Ev_0\)
the discriminant is \[
\frac{P(v_0)\{P(v_0)+4v_0(H+v_0)\}}{v_0^2}.
\] The polynomial \(P\) is square-free by its discriminant
\(E(E+4H)\ne0\), and \(P(0)=H^2\), \(P(-H)=-EH\) are nonzero. Positivity
on positive inputs justifies all nonvanishings. A factor of \(P\) occurs
to odd order, proving nonsquareness. The argument includes \(n=3\) with
\(H=E=1\).

Take the order at \(G\) on \(K_0(u)\) and extend first to \(K_0(u)(z)\)
by assigning a polynomial in \(z\) the minimum order of its
coefficients. This is multiplicative since products of nonzero reduced
polynomials are nonzero. In particular the residue of \(z\) is
transcendental over the residue field. This choice keeps the adjacent
coordinate free while detecting the pole of \(V\). For \(n=3\),
\(xL=a_1/u\) and for larger \(n\) it lies in \(K_0^\times\). Neither
produces a zero or pole at \(G\). Thus \(V\) has order \(-1\).

For \(j<n\) the lower coordinates are nonconstant in \(K_0\) and their
weight reciprocals are regular. For \(j=n\), the residue \(\alpha\) of
\(u\) is outside \(K_0\) by irreducibility. Hence \(1-S_i/(A+\alpha)\)
is outside \(K_0\) as well. The denominator \(M_n-\beta_i S_n\) has
degree at most one in \(u\) and is nonzero, so it cannot have \(G\) as a
factor. All lower coefficients are units, and no lower term has negative
order. The largest remaining top exponent again has uniquely least
order. Descent leaves exactly the two possible adjacent pairs at heights
through three.

The order just used is one way to shorten the argument of \cite[§6, Elimination of higher heights]{4}. In that proof one first differentiates
in the free variable to make the coefficients of the powers of \(V\)
constant. Keeping the residue of the free variable transcendental
permits a direct order comparison for arbitrary algebraic coefficients.

\subsection{5.6 The intersection at the
bottom}\label{the-intersection-at-the-bottom}

Use the appendix variables \[
t=z_{12},\qquad u=z_{23},\qquad X=(1-u)/u,\qquad
Y=\frac{t^2}{(1-t)q_0(t)}.
\] Here \(u\) is once again a pair coordinate. The appendix proves
independence of \(X,Y\) and the identities \[
(-\omega_{12})^{-1}=X/(1-t),\qquad
(-\omega_{23})^{-1}=Y/u^2 .
\] Thus after moving one pair to the other side, a relation is \[
\sum_r X^r F_r(Y)=\sum_s Y^s H_s(X)
\] where each coefficient is algebraic over its indicated rational
function field. For example \(t\) is algebraic over \(\mathbb C(Y)\)
since \(Y\) is a nonconstant rational function of it. A common
denominator \(d\) for all exponents gives independent variables
\(U=X^{1/d}\) and \(V=Y^{1/d}\). This \(V\) replaces the multiplier
notation local to Section~5.5.

Here is a separation argument that avoids choosing values of algebraic
functions at branch points. Use the formal Euler operator
\(D_U=U\partial_U\) fixing \(V\). Derivations extend uniquely through
separable algebraic extensions by differentiating the minimal polynomial
\cite{Co}. Thus \(D_U\) kills the left coefficients and preserves the
field of elements algebraic over \(\mathbb C(U)\). For any one left
exponent \(k=dr\), apply the polynomial \[
\prod_{k'\ne k}\frac{D_U-k'}{k-k'}
\] over the other left exponents. Divide by \(U^k\). The chosen \(F_r\)
is now a sum of the right powers \(V^{ds}\) with coefficients algebraic
over \(\mathbb C(U)\). Differentiate in \(U\). Independence of the
powers of \(V\) over that algebraic extension forces all differentiated
coefficients to vanish. An algebraic function of \(U\) killed by
\(\partial_U\) is constant, since differentiating its monic minimal
polynomial forces each coefficient to have zero derivative by
minimality. Thus the only common values are finite linear combinations
of \(X^rY^s\). The coefficients are real by conjugation and uniqueness,
using the positive branches. A relation with just one side is trivial by
transcendence of the other variable.

Reading off both presentations gives exactly the entries of \(e_{rs}\).
Independence of the common monomials gives independence of the vectors.
For rational coefficients consider a nonzero row with fixed \(r\), and
largest participating \(s=s_*\). At a simple root of \(q_0\) the terms
have distinct orders \(-s\). At \(t=1\) the orders are \(r-s\). Both
minima are unique, so rationality of the sum implies \(-s_*\) and
\(r-s_*\) are integers. Remove that rational summand and repeat. All
participating indices are integral. A polynomial row is impossible
because the first order is strictly negative. This completes the proof
of Theorem~5.1.~\(\square\)

This bottom calculation is related in form to separate polynomiality
\cite{KL}. In that setting one starts with separate conditions on a
product. Here the observed functions originally have a single real
argument. Algebraic independence and the elimination at higher levels
are needed before two formal variables are available. Abelian functional
equations for webs \cite{Pi} likewise ask when sums of functions of
prescribed coordinates vanish. The weight powers and the restriction to
algebraic germs are essential features of the present kernel.

\subsection{5.7 Returning to exceptional
pairs}\label{returning-to-exceptional-pairs}

\textbf{Corollary~5.2 (\cite{2,4}).} The sum of the spaces
\(\mathcal E_{ij}\) is direct in the sense of finite sums. At most one
pair is finite dimensional. For any three distinct positive heights the
generated algebra is infinite dimensional. The possible patterns are all
pairs infinite, or exactly one prescribed pair of dimension two or three
with all others infinite.

\textbf{Proof.} Take polynomial coefficients of degree at most two and
exponent two. An identity on \(I\) gives an identity of germs at
\(x_0\). Theorem~5.1 forces each polynomial to vanish. The individual
spaces have dimension three by Lemma~3.1. A nonzero \(v^2\) cannot lie
in two of them. Any triple contains an infinite pair, which generates a
subalgebra of the algebra of the triple.

For a prescribed pair use \(v=1/(-\omega_{ij})\) or
\(v=\sqrt{z_{ij}}/(-\omega_{ij})\). These realize \(P=1\) and \(P=Z\)
respectively and have the stated dimensions. For the all-infinite
pattern take \(v=x(\log x)^{5/4}\), analytic on the entire ray. The
comparisons of Corollary~4.3 apply. Section~3.1 realizes each speed.~\(\square\)

In particular, three is the least number guaranteeing infinite dimension
for every interpolation in this class. For the Kneser interpolation the
least number is two. One field by itself generates a one-dimensional
algebra. Enlarging the numerator class in the relation problem does not
change any of these dimension counts.

\subsection{5.8 What changes after adjoining a
logarithm}\label{what-changes-after-adjoining-a-logarithm}

An example in \cite[§10, Beyond algebraic coefficients]{4} makes the
algebraic hypothesis more precise than the unrestricted analytic
counterexample. Return to the two adjacent pairs and allow only exponent
one. On the first side adjoin \[
 \ell_1(t)=\frac{1-t}{t}+\log\frac{1-t}{t^2},
\] and on the second side adjoin \(\ell_2(u)=\log((1-u)/u)\). In the
notation of Section~5.6, \[
\ell_1(t)=L+\log(L(1+L))=\log X=\ell_2(u).
\] Multiplying the two presentations of \(XY\) by successive powers of
this common value gives infinitely many relations at a single exponent.
They remain independent for positive powers modulo the algebraic
relations. To see this, look at the second slot and divide by its
nonzero rational prefactor. Continuation around zero changes \(\ell_2\)
by \(-2\pi i\) on every turn, so any nonconstant polynomial in
\(\ell_2\) takes infinitely many values at a generic base point. An
algebraic germ could take only finitely many. One can choose the loop
avoiding the finite branch and pole set of a putative algebraic
function. The original real germ fixes the starting determination.

In fact, with precisely the two rational function fields extended by
these logarithms the common values are \(XY\,\mathbb R(\log X)\). Here
is a direct verification following \cite{4}. On division by \(XY\) the
two fields become \(\mathbb R(L,Z)\) and \(\mathbb R(X,Z)\) where
\(Z=\log X\). The original variable \(L\) is essential. To see
independence of \(L,X,Z\), substitute \(X=e^L L(1+L)\) and
\(Z=L+\log(L(1+L))\). A polynomial relation becomes a finite sum \[
\sum_{j=0}^n e^{jL}[L(1+L)]^j P_j(L,\log(L(1+L)))=0
\] with at least one nonzero polynomial \(P_j\), since replacing the
last variable by its sum with \(L\) is invertible. A nonzero polynomial
in \(L\) and \(\log(L(1+L))\) has a leading term given by highest degree
in \(L\), then highest logarithmic degree, since
\(\log(L(1+L))\sim2\log L\). Hence the largest exponential with nonzero
polynomial dominates. The relation would extend along \(L>0\) by real
analyticity, which is impossible. The intersection of the two rational
fields is now \(\mathbb R(Z)\) by formal differentiation in \(L\) with
\(X,Z\) fixed. This proves the assertion.

Pirio \cite{Pi} studies sums of single-variable functions of rational
inner maps in two independent variables. Fazoli and Pereira \cite{FP}
address the differential field of definition of abelian relations for
codimension-one webs on complex projective manifolds. Those questions
concern the regularity or field of solutions of a web problem. The
calculation here specifies both allowed outer fields and both weights.
It determines the intersection itself. No web classification is used to
justify passing from the one-dimensional tower curve to independent
formal variables.

\section{6. From local forecasts to a law on the real
circle}\label{from-local-forecasts-to-a-law-on-the-real-circle}

\subsection{6.1 What has to be
specified}\label{what-has-to-be-specified}

Let \(U\) have a continuous density \(r\) on \([0,1]\) and put
\(Y=K_b(U)\). Then \[
p_Y(K_b(u))=r(u)/K_b'(u),\qquad p_Y(b-)=r(1)/v(b).
\] If the coordinate is replaced by \(h\circ A_b\) and the phase by
\(h(U)\), the random variable \(Y\) remains unchanged. Its phase density
at \(h(u)\) becomes \(r(u)/h'(u)\). In particular the endpoint factors
cancel. A uniform phase is consequential only when the coordinate in
which it is uniform has been specified independently.

We describe the approach of \cite{3}. It separates three questions. Which
real forecast laws permit arbitrarily small changes preserving the
original forecast on average? Which maps between their parameters permit
the same changes at both levels? How does an additional rule for
reporting a phase on a glued cell determine a probability measure? The
last question requires an extra hypothesis even after the first two have
been answered.

\subsection{6.2 Threshold tests and their infinitesimal
operator}\label{threshold-tests-and-their-infinitesimal-operator}

Assume a nonempty family of distributions on \(\mathbb R\) with strictly
positive \(C^1\) densities, closed under all positive affine changes of
variable. Suppose the two quartiles \(q_1,q_3\) determine a member
uniquely. Parametrize it by \[
z=m+is,\quad m=(q_1+q_3)/2,\quad s=(q_3-q_1)/2>0 .
\] Any ordered quartile pair can be obtained by a unique positive affine
change from a given pair. Thus the threshold probabilities have the form
\[
H_y(z)=P_z((-\infty,y])=G(t),\qquad t=(y-m)/s,
\quad G(-1)=1/4,\quad G(1)=3/4 .
\] Write \(f=G'\). There is no moment requirement on observations.

At each \(z\) allow random \(Z_j=z+\delta_j\in\mathbb H\) satisfying \[
|\delta_j|\le r_j\ \text{almost surely},\qquad
r_j\downarrow0,\qquad h_j=\mathbb E|\delta_j|^2>0 .
\] An exact update means \(\mathbb E P_{Z_j}=P_z\) as measures. The
infinitesimal version requires the difference on each fixed half-line to
be \(o(h_j)\). For two levels impose also
\(\mathbb E P_{F(Z_j)}=P_{F(z)}\), exactly or with the analogous error,
for the very same sequence. The map \(F:\mathbb H\to\mathbb H\) is
\(C^2\). Sequences may vary with the starting state. The average
constraint is Bayes plausibility in the sense of \cite{KG}. Locality and
restriction to a common family of posterior laws supply the additional
content.

\textbf{Lemma~6.1 (\cite{3}, operator recovery).} At any state admitting
infinitesimal updates, the normalized first and second moments converge
to \(b_z\) and \(\Sigma\), respectively, in the sense \[
\frac{\mathbb E\delta_j}{h_j}\to b_z,\qquad
\frac{\mathbb E(\delta_j\delta_j^\top)}{h_j}\to\Sigma .
\] The matrix is positive semidefinite with trace one. The pair
\((s b_z,\Sigma)\) is independent of the state wherever updates exist.
The operator \[
\mathcal L H=b_z\cdot\nabla H+\tfrac12\operatorname{tr}(\Sigma D^2H)
\] annihilates all \(H_y\) there, and also \(H_y\circ F\) for common
updates.

\textbf{Proof.} Two distinct thresholds have independent gradients
\(-f(t)(1,t)/s\). Taylor's formula with bounded second derivatives for
these two tests gives \(\mathbb E\delta_j=O(h_j)\). The normalized
second moment belongs to the compact set of positive semidefinite
matrices of trace one. Choose a convergent subsequence of both moments.
For each \(C^2\) test, the expected second-order Taylor remainder
divided by \(h_j\) is bounded by a modulus of continuity of its Hessian
on the shrinking ball. Thus the limiting operator has the stated
annihilation property, with a single subsequence chosen before testing.

Set \(\beta=s b_z\) and
\(q(t)=\sigma_{11}+2\sigma_{12}t+\sigma_{22}t^2\). The three Hessian
entries multiplied by \(s^2\) are \(f'\), \(tf'+f\) and \(t^2f'+2tf\).
Therefore \[
 q f'+(q'-2\beta_1-2\beta_2 t)f=0.
\] The numerator of \(f'/f=(2\beta_1+2\beta_2t-q')/q\) cannot be
identically zero because a positive constant is not integrable on the
line. If \(\sigma_{22}>0\), the nonnegative quadratic cannot have a
double real zero, since a nonzero affine numerator could not cancel it
to give a continuous ratio. The quadratic is irreducible over the reals.
Its reduced fraction determines the matrix and \(\beta\) up to a
positive factor. If \(\sigma_{22}=0\), positivity forces
\(\sigma_{12}=0\) and the ratio is polynomial, determining the same data
up to scale in this separate case. A zero matrix would force zero drift
by the two gradients. Trace normalization removes the factor. Every
convergent subsequence must give the same limit, proving convergence.~\(\square\)

\subsection{6.3 The one-level
alternatives}\label{the-one-level-alternatives}

\textbf{Theorem~6.2 (\cite{3}, one level).} Exact and infinitesimal
existence at every state are equivalent. Up to a positive affine
transformation of the standardized variable the possible densities are
\[
 C e^{-t^2/2},\qquad
 C_{\alpha,\nu}(1+t^2)^{-\alpha}\exp(\nu\arctan t),
 \qquad \alpha>1/2,\quad \nu\in\mathbb R .
\]

\textbf{Proof.} In the horizontal rank-one case the logarithmic
derivative is affine and its slope must be negative by integrability.
This gives the Gaussian. In the positive definite case use the linear
change \[
S(m,s)=\left(m-\frac{\sigma_{12}}{\sigma_{22}}s,\
\frac{\sqrt{\det\Sigma}}{\sigma_{22}}s\right).
\] It fixes the real boundary pointwise and
\(S\Sigma S^\top=(\det\Sigma/\sigma_{22})I\). The transformed family
still has location and scale form, with a possibly different
standardized law. Divide the operator by its positive covariance factor.
In these coordinates it is \[
\mathcal L=\tfrac12\Delta+\frac{\beta}{s}\cdot\nabla
\] for a new constant vector \(\beta\). The threshold equation becomes
\[
(\log f)'=\frac{2\beta_1+2(\beta_2-1)t}{1+t^2}.
\] Integration gives \(\nu=2\beta_1\), \(\alpha=1-\beta_2\). The
arctangent factor is bounded above and below by positive constants, so
integrability is exactly \(\alpha>1/2\).

Conversely, for the displayed Gaussian take horizontal covariance of
size one and \(\beta=(0,-1/2)\). For the other laws use the isotropic
operator just obtained. Start the diffusion with constant noise matrix
\(\Sigma^{1/2}\) and drift \(\beta/s\) and stop upon leaving a radius
\(\epsilon<s/2\) disk or at time \(\epsilon^2\), whichever occurs first.
Coefficients are smooth and bounded on the closed disk and may be
extended smoothly with a cutoff for this local construction. Each
threshold of the stopped process is a bounded martingale by Itô's
formula. The stopped state is nontrivial because \[
\mathcal L|w-z|^2=\operatorname{tr}\Sigma+2(w-z)\cdot b_w>0
\] on a sufficiently small disk and the stopping time is positive almost
surely. Taking expectations gives strictly positive mean squared
displacement. Shrinking the radii gives exact updates on every
threshold, hence equality of measures. The inverse affine change to
quartile coordinates preserves the identities and shrinks neighborhoods
to neighborhoods.~\(\square\)

The symmetric case \(\nu=0\) is Pearson VII and the skew case is Pearson
IV. Forman and Sørensen \cite{FS} treat Pearson diffusions with linear
drift and quadratic squared diffusion coefficient. The polynomial
equation here comes from annihilating a whole collection of distribution
functions on a two-dimensional state space. Multiplication of the
isotropic operator by \(s^2\) produces a half-plane diffusion of the
kind studied by Baldi et al.~\cite{BCFY}. Their hitting-law construction
helps explain the skew factor. The inverse step in Lemma~6.1 explains
why these alternatives exhaust the present experiment.

\subsection{6.4 A common update and a nonlinear
boundary}\label{a-common-update-and-a-nonlinear-boundary}

\textbf{Theorem~6.3 (\cite{3}, two levels).} Suppose \(F=(u,v)\) extends
continuously to a nonempty open real interval \(J\) with
\(F(x)=(\phi(x),0)\) there and \(\phi\) non-affine. Common infinitesimal
updates exist at every state if and only if the family is \[
C_{m+is}(dy)=\frac{s\,dy}{\pi((y-m)^2+s^2)}
\] and \(F\) is holomorphic or antiholomorphic. Exact updates then
exist. Every admissible infinitesimal sequence has normalized limits
\(0\) and \(I/2\) in Lemma~6.1.

\textbf{Proof.} Apply the chain rule to all composed thresholds. The
resulting matrix and drift at the target also annihilate all its
thresholds. Uniqueness up to speed, including the zero case, gives for
some \(\lambda(z)\ge0\) \[
DF\,\Sigma\,DF^\top=\lambda\Sigma,\qquad
\mathcal L F=\lambda b_{F(z)} .
\] In the horizontal case the first equation gives \(v_m=0\),
\(\lambda=u_m^2\). With \(\beta_2<0\) the second component gives \[
(\beta_2/s)v'(s)=u_m^2\beta_2/v(s).
\] Thus \(|u_m|\) is fixed on each horizontal line. Continuity fixes its
sign whenever it is nonzero, so \(u\) is affine along that line. Its
boundary limit is affine, as can be seen by recovering the coefficients
at two points of \(J\). This is excluded.

In the positive definite case conjugate by \(S\) as in Theorem~6.2. This
preserves the boundary data. In the new coordinates \[
DF\,DF^\top=\lambda I,\qquad
\tfrac12\Delta F+s^{-1}DF\beta=(\lambda/v)\beta .
\] On the open regular set, \(DF\) is a similarity with locally constant
orientation. One of the Cauchy--Riemann systems holds locally. On the
interior of the critical set \(DF=0\). The components are harmonic on
the union of these two open sets, which is dense. Continuity of the
Laplacian gives harmonicity everywhere. Since the map is nonconstant
there is a regular ball. Real analyticity extends the Cauchy--Riemann
system on it throughout the connected domain.

If \(\beta\ne0\), write \(DF=\rho O\) on this ball,
\(\rho=\sqrt\lambda>0\) and \(O\) orthogonal. The drift equation implies
\(O\beta=(\rho s/v)\beta\). Norms give \(v=\rho s\), so \(O\) fixes
\(\beta\). Its stabilizer in dimension two has two elements and
continuity makes \(O\) constant. The derivative of \(O^\top F\) is
\(\rho I\), and equality of mixed derivatives makes both derivatives of
\(\rho\) zero. Hence \(F\) is affine on the ball and everywhere by
analyticity, a contradiction. Consequently \(\beta=0\) and the density
is standard Cauchy in the new coordinates. Its quartiles are exactly
\(m-s,m+s\) there. Since the original parameters were defined by these
same quartiles, \(S\) must be the identity. Trace normalization gives
the claimed limits.

Conversely \(H_y(z)=\arg(z-y)/\pi\) is harmonic, as is its composition
with either orientation of a conformal map, including at branch points.
Uniform probability on a sufficiently small centered circle gives both
means exactly.~\(\square\)

Harmonic morphisms are maps pulling local harmonic functions back to
harmonic functions \cite{Fu}. In the present problem the tests initially
comprise only thresholds, and the underlying operator is unknown. Lemma~6.1 provides the missing operator identity. The boundary assumption does
real work. The identity map repeats the first test and permits all laws
of Theorem~6.2. Nor does every proposed nonlinear boundary trace admit a
holomorphic or antiholomorphic self-map.

\textbf{Information normalization.} Suppose instead the continuous
boundary values for \(x\ge1\) are \(F(1/p)=I(p)\) real, with
\(I(pq)=I(p)+I(q)\) for \(0<p,q\le1\) and \(I(e^{-1})=1\). Continuity of
the additive function \(t\mapsto I(e^{-t})\) on the nonnegative ray
gives \(I(p)=-\log p\). The trace is non-affine. For a holomorphic
solution subtract \(\operatorname{Log}\) and reflect across an interval
of zero boundary values. The identity theorem forces equality. For an
antiholomorphic solution use \(\bar F\) in the same argument, which is
impossible because its imaginary part is negative. Thus the unique map
is \(\operatorname{Log}\). Dividing the output by \(\log b>0\) gives the
inverse exponential in the units of Section~2.

\subsection{6.5 Randomized observations and the
logarithm}\label{randomized-observations-and-the-logarithm}

The complex location and scale parameter is classical \cite{Mc}.
Invariance under fractional linear transformations is one way to
characterize the Cauchy type \cite{Kt}. Letac \cite{Le} studies measurable
functions that send Cauchy laws to Cauchy laws. In \cite[§§2--3]{Le81}
Letac relates the deterministic problem to harmonicity, a vanishing
complex gradient square and almost everywhere real boundary values, and
explains the link with Brownian paths. The calculation with \(h^2\)
below recovers a related differential condition in two real dimensions.
Here an interior boundary value is admissible because we permit a
probability law at each input. The distinction matters for the negative
inputs of a logarithm. Pick functions also appear in the Markov chain
construction of Letac and Malouche \cite{LM}. Their Nevanlinna
normalization and transition construction should be distinguished from
the following requirement on all input laws.

\textbf{Theorem~6.4 (\cite{3}, preserving kernels).} For Borel Markov
kernels on \(\mathbb R\) with \(C_z K=C_{F(z)}\) for every
\(z\in\mathbb H\) and some \(F:\mathbb H\to\mathbb H\), the possible
\(F\) are exactly the holomorphic and antiholomorphic self-maps,
including constants. The kernel for each \(F\) is unique up to equality
of rows off one Lebesgue null set. Its row is \(C_{F^*(x)}\) where
\(F^*\) is the finite nontangential trace, with \(C_r=\delta_r\) at a
real parameter.

\textbf{Proof.} Set \(T(w)=(w-i)/(w+i)\). For \(n\ge1\) the bounded
analytic function \(T^n\) is the Poisson extension of its boundary
function \cite{ABR}. Hence \[
\int T(y)^n\,C_w(dy)=T(w)^n .
\] With \(h=T\circ F\) we see from the kernel identity that \(h\) and
\(h^2\) are harmonic, being Poisson extensions of bounded row moments.
This gives smoothness without assumptions on \(F\). In complex
derivatives, \[
0=\Delta(h^2)=8 h_z h_{\bar z}.
\] The first derivative is holomorphic and the second antiholomorphic
because \(h\) is harmonic. Unless one vanishes identically, its nonzero
set contains an open disk where the other vanishes. This yields the two
orientations globally.

Conversely \(h\) is a bounded analytic or conjugate-analytic disk-valued
function. Fatou's theorem gives its trace almost everywhere. The trace
cannot equal \(1\) on a set of positive measure. Indeed after
conjugation if necessary and mapping the domain to the disk,
\(\log|1-h|\) is harmonic, bounded above by \(\log2\), and has fixed
finite circle means. Fatou's lemma applied to \(\log2-\log|1-h|\) rules
out a positive-measure set of infinite radial limits. Thus \(F^*\) is
finite almost everywhere. Take a Borel version by limits along a fixed
approach and an arbitrary row on the exceptional set.

Poisson representation for the bounded harmonic functions \(h^n\) proves
that these proposed rows reproduce every positive Cayley moment. Complex
conjugation supplies the negative moments and total mass supplies the
zeroth one. Trigonometric polynomial approximation on the circle
identifies the laws since \(T\) embeds the real line in that circle. For
any other kernel the same Poisson extensions force equality of each
boundary moment almost everywhere by boundary convergence. Intersect the
countably many full-measure sets and repeat the determining argument row
by row.~\(\square\)

For the logarithm this yields \[
 K(x,\cdot)=
 \begin{cases}
 \delta_{\log x},&x>0,\\
 C_{\log|x|+i\pi},&x<0 .
 \end{cases}
\] The arbitrary choice at zero has no effect. For \(z=i\), the output
is \(C_{i\pi/2}\). Half of the rows sampled under \(C_i\) are
deterministic and half have scale \(\pi\). Averaging row scales would
give no general rule for mixing Cauchy laws. The Poisson identity
explains the exact result.

More strongly, if a preserving kernel agrees with the positive
deterministic prescription on any positive-measure subset of
\((0,\infty)\), the same map is forced. In the holomorphic case the
difference of the two bounded Cayley transforms has trace zero there. A
nonzero bounded analytic function cannot do this. After a disk change
with nonzero value at zero, the submean inequality for its log modulus
and Fatou's lemma give the preceding contradiction. In the
antiholomorphic case \(\bar F\) takes values in the lower half-plane.
Write it as a quotient of bounded analytic functions by applying the
lower half-plane Cayley map and its inverse. Do likewise for
\(\operatorname{Log}\) in the upper half-plane. Cross multiplication
gives a bounded analytic function with zero trace on the specified set,
so \(\bar F=\operatorname{Log}\), again impossible. Thus a deterministic
prescription on positive inputs forces randomization on negative ones.

\textbf{A check on composition.} If the kernels for \(F_1\) and \(F_2\)
are applied in that order, the parameter becomes \(F_2(F_1(z))\). There
is a subtlety with representatives. If \(N\) is a Lebesgue null set then
\[
\int K_{F_1}(x,N)\,C_i(dx)=C_{F_1(i)}(N)=0 .
\] The strictly positive density of \(C_i\) ensures \(K_{F_1}(x,N)=0\)
for almost every input. Thus changing the second kernel on \(N\) has no
effect on the equivalence class of the composite, even with point-mass
rows in the first kernel. Uniqueness in Theorem~6.4 proves the
composition rule of \cite{3}. A constant point mass as an output at one
interior state would force that same row almost everywhere, by applying
positivity to the complement of its support. This explains the
nondegenerate output convention.

For a bounded boundary test \(k\) let \(\mathcal P k\) be its Poisson
extension. The identity on laws is the operator equality \[
\mathcal P(K_F k)=(\mathcal P k)\circ F .
\] It specifies the direction in which a composition operator is being
used. In the analytic setting related questions about adjoints on Hardy
spaces are studied by Elliott \cite{El}. Here the argument only requires
bounded harmonic tests and their boundary representatives. In the
deterministic case the output point is the real trace of the map almost
everywhere, recovering the boundary mechanism in \cite{Le}. With a
nonreal trace the row represents evaluation inside the half-plane.

This operator formulation also clarifies the relation to common updates.
For any exact first-level mixture, without a small-support restriction,
Tonelli's theorem on each Borel event gives \[
\mathbb E P_{F(Z)}=\mathbb E(P_Z K_F)=(\mathbb E P_Z)K_F=P_{F(z)}
\] in the Cauchy case. Conversely, existence of arbitrarily small common
updates under the non-affine trace hypothesis first gives Theorem~6.3,
then Theorem~6.4 supplies one kernel working simultaneously for all
states. Nothing in this argument identifies observation inputs with
pairs of points on a complex cell.

\subsection{6.6 Why the edge must be
tested}\label{why-the-edge-must-be-tested}

Take the upper half of the glued sphere of Section~2, including the real
circle and initially omitting \(P_+\). Call this space \(M_b\) and its
boundary circle \(\mathcal C_b\). Use the ordinary coordinate off the
seam and the chord coordinate on the seam, pulling the arc side back by
\(g=\operatorname{Log}/\lambda\). The identified open sides above the
real line are interior points.

\textbf{Definition~B (phase forecast).} Fix \(b>\eta\). A phase forecast
assigns to each \(p\in M_b\) a Borel probability measure \(\nu_p\) on
\(\mathcal C_b\) subject to the following requirements.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  The assignment is weakly continuous on \(M_b\), with
  \(\nu_p=\delta_p\) for every \(p\in\mathcal C_b\).
\item
  At each interior point, including every point of the seam, there is a
  sequence of local two-level updates in the specified chart as in
  Section~6.2, with \(P_z=C_z\) and \(F=g\). For the same sequence,
  writing \(p_j\) for the state of coordinate \(Z_j\), require \[
   \mathbb E\int k\,d\nu_{p_j}-\int k\,d\nu_p=o(h_j)
   \qquad (k\in C(\mathcal C_b,\mathbb R)).
  \]
\end{enumerate}

In the infinitesimal formulation the two threshold tests also have error
\(o(h_j)\). In the exact formulation all three errors vanish. Here
\(h_j=\mathbb E|\delta_j|^2>0\), and the sequence chosen at \(p\) works
for every fixed test without a uniform error rate. Only the tail needs
to stay in the chart. The definition does not presume an Abel coordinate
for measuring phase.

\textbf{Lemma~6.5 (\cite{3}, phase tests).} For a family satisfying
condition 1 of Definition~B, either form of condition 2 is equivalent to
harmonicity of every \(H_k(p)=\int k\,d\nu_p\) in the interior.

\textbf{Proof.} In a closed coordinate disk let \(D\) be the harmonic
function with boundary values \(H_k\). If \(H_k-D\) is positive
somewhere, \(H_k-D+\epsilon|z|^2\) has an interior maximum for
sufficiently small \(\epsilon>0\). At that point the normalized moment
limits from Theorem~6.3 imply that the expected increment of \(D\) is
\(o(h_j)\) and that of \(|z|^2\) is \(h_j+o(h_j)\). The increment of
\(H_k\) is \(o(h_j)\) by assumption. The perturbed increment is positive
for large \(j\), contradicting the maximum. Apply the same argument to
\(-H_k\). Conversely uniform circles in the chart reproduce all three
families of harmonic tests exactly.~\(\square\)

If one tests only away from the seam the conclusion fails. On the
unglued upper cell prescribe the correct point masses on the real
segment. At the paired points \(a+it\) and \(f(a+it)\) prescribe \[
(1-t/d)\delta_{[a]}+(t/d)\sigma,\qquad 0\le t\le d,
\] for any law \(\sigma\) on \(\mathcal C_b\). These continuous boundary
data agree at the corners as measures on the quotient. Integrating
against harmonic measure in the Jordan domain gives matching continuous
values on both sides, with arbitrary limiting vertex law. The missing
requirement is harmonicity across the identified sides.

\subsection{6.7 Filling the puncture and measuring the
speed}\label{filling-the-puncture-and-measuring-the-speed}

\textbf{Theorem~6.6 (\cite{3}, phase law).} For each \(b>\eta\) there is
exactly one phase forecast in the sense of Definition~B, the same for
both formulations by Lemma~6.5. As \(p\to P_+\) it tends in total
variation to harmonic measure at the filled point. If \(X_b\) denotes
the representative of this limiting law in \([0,1)\), then \[
\Pr(X_b\le y)=1+A_b(y),\qquad
g_b(y)=A_b'(y)\quad(0\le y\le1),
\] where the density is extended continuously to the endpoints.

\textbf{Proof.} In the disk coordinate of Section~2 each bounded
harmonic test has a removable singularity at the origin. Uniqueness for
the Dirichlet problem gives the integral against harmonic measure.
Conversely these integrals define weakly continuous laws including the
given point masses on the boundary. At \(\zeta\) the Poisson density
relative to normalized angular measure is \[
\frac{1-|\zeta|^2}{|e^{it}-\zeta|^2}.
\] It tends uniformly to one at zero, proving total variation
convergence. The additive constant used in normalizing \(A_b\) rotates
the disk and preserves this measure.

Each class of real points under \(y\sim b^y\) has exactly one
representative in \([c,b^c)\) for every real \(c\). A point below \(c\)
is iterated forward until entry. A point at least \(b^c\) is iterated by
the real logarithm to base \(b\) until entry. Monotonicity prevents
skipping, and a bounded infinite orbit before entry would give a fixed
point. Equivalently, \(A_b\) identifies these intervals with half-open
intervals of length one. The piecewise choices are measurable. On
\([0,1)\) the increasing coordinate \(1+A_b\) ranges from zero to one
with the latter excluded. Its exponential gives the boundary angle, so
this coordinate is uniform. Differentiation proves the formula.~\(\square\)

At \(b=e\) the fold from \([a,q)\) is particularly simple. Leave \(y<1\)
unchanged and send \(y\ge1\) to \(\log y\). Indeed \(0<a<1<q=e^a\) and
the latter part lands in \([0,a)\). The same two-piece rule cannot be
used without checking the position of the cell for other bases.

The law determines the full increasing coordinate. If another normalized
increasing solution \(B\) makes \(1+B(X_b)\) uniform, its distribution
function on \([0,1]\) forces \(1+B(y)=1+A_b(y)\) there. The recurrence
transports equality to the line. In comparison, knowing only \(g_b(1)\)
fixes the integer speeds while allowing the sine-cubed perturbation of
Section~1.

\subsection{6.8 Where the mass goes for large
bases}\label{where-the-mass-goes-for-large-bases}

Write \(k_b=g_b(1)\). The derivative identities in Section~2 give \[
k_b=B_b/R,\qquad v(b)=b\log b/k_b .
\] Thus \(k_b\to0\). A small endpoint density alone would not imply
concentration. The following uniform estimate does \cite{1,3}. Fix
\(0<c_0<1\). For \(c_0\le y\le1\) we have \[
A_b'(y)=\frac{A_b'(\log y/\lambda)}{\lambda y},
\qquad \frac{\log y}{\lambda q}=O_{c_0}(1/R).
\] Derivative distortion for \(D\) on the disk of radius \(c\) in
Section~2.6, with \(c\to1\), bounds the modulus of the derivative
relative to its central value between \((1-r)/(1+r)^3\) and
\((1+r)/(1-r)^3\) at relative radius \(r\). Real derivatives are
positive. Consequently \[
g_b(y)=\frac{k_b}{y}\left(1+O_{c_0}(R^{-1})\right),
\quad
\Pr(X_b\ge c_0)=k_b\log(1/c_0)\left(1+O_{c_0}(R^{-1})\right).
\] After conditioning on \(X_b\ge c_0\), division by this probability
gives relative error \(O_{c_0}(R^{-1})\) from the density
\(1/(y\log(1/c_0))\) on that interval. Integrating the absolute error
proves convergence in total variation. Thus the unconditional law
concentrates at zero while the conditional logarithm becomes uniform.
The fixed lower cutoff matters because the argument uses a bounded
\(\log y\).

\section{7. What the experiments can
distinguish}\label{what-the-experiments-can-distinguish}

\subsection{7.1 Two endpoint densities and one
flow}\label{two-endpoint-densities-and-one-flow}

There are two intervals in the probabilistic description. The
representative \(X_b\) lies in \([0,1)\) and the output \(Y_b=b^{X_b}\)
lies in \([1,b)\). If \(U=1+A_b(X_b)\), then \(U\) is uniform and
\(Y_b=K_b(U)\). Change of variables gives \[
 p_{Y_b}(y)=\frac{g_b(\log y/\log b)}{y\log b},\qquad
 p_{Y_b}(b-)=\frac{k_b}{b\log b}=\frac1{v(b)} .
\] The factor \(b\log b\) is the Jacobian of the last exponential.
Equivalently, as in \cite{3}, the slope of the quantile at probability
one is \(1/k_b\) for the first law and \(v(b)\) for the second. Both
have finite one-sided derivatives for each fixed base.

The time test in Section~4 therefore has the representation \[
J(x)=\int_x^{x^2}\frac{k_b}{b\log b}\,db
=\int_1^2 k_{x^r}\,\frac{dr}{r}.
\] Thus the relevant statistic is a weighted integral of endpoint
densities over bases, with total weight \(\log2\). More generally,
suppose an independent family of positive densities gives an analytic
endpoint function \(k_b>0\) on a ray and one defines an interpolation
speed by \(b\log b/k_b\). If this integral tends to zero more slowly
than \((\log x)^{-1/2}\) in the sense of Theorem~4.2, every pair is
infinite dimensional. No other feature of the densities enters that
conclusion.

For the canonical family there is also a way to replace the endpoint by
a fixed tail event. Given \(0<c_0<1\), the estimate in Section~6.8 holds
uniformly for \(b=x^r\), \(1\le r\le2\), since
\(\log\log b\ge\log\log x\). All terms are positive. Integration gives
\[
\frac{1}{\log(1/c_0)}\int_1^2
  \Pr(X_{x^r}\ge c_0)\frac{dr}{r}
= J(x)\left(1+O_{c_0}((\log\log x)^{-1})\right).
\] This compares two observation schemes with the same asymptotic test.
The fixed-tail version relies on distortion at large base. For general
densities the endpoint value can be changed inside a tiny neighborhood
of one while compensating the mass in the same tail. Their fixed-tail
probabilities could therefore coincide.

\subsection{7.2 Finite observations of a finite
sum}\label{finite-observations-of-a-finite-sum}

Let \(\Omega=[\alpha,\beta]\subset(1,\infty)\) with \(\alpha<\beta\) and
choose \(m\) distinct pairs. From each take the three functions
\(z^k/\omega^2\) for \(0\le k\le2\). Write the resulting list as
\(F_1,\ldots,F_{3m}\). By Theorem~5.1 the restrictions remain
independent on \(\Omega\), since an identity there holds on its
interior. Thus the vectors \((F_1(x),\ldots,F_{3m}(x))\) span
\(\mathbb R^{3m}\) as \(x\) varies over the interior. Otherwise a
nonzero linear functional annihilates them all. Select a basis
successively. This gives \(3m\) distinct evaluation points at which a
member of the sum determines all its coefficients.

For such a selection let \(M\) be the evaluation matrix. Its determinant
is nonzero and \[
\|\delta c\|_\infty\le\|M^{-1}\|_\infty\|\delta y\|_\infty
\] for perturbations of the measured values and recovered coefficients.
For each fixed collection the determinant is analytic in all sample
points and is not identically zero. The nonsingular choices form an open
dense set by the identity theorem. This gives no height-independent
bound on the inverse norm. Also it presupposes membership in the sum.
Adding a nonzero analytic function vanishing at the selected points
shows why finite sampling cannot certify an unrestricted functional
identity.

\subsection{7.3 Two distances and the scale of the
perturbation}\label{two-distances-and-the-scale-of-the-perturbation}

Fix a compact interval \(\Omega=[\alpha,\beta]\) with
\(\eta<\alpha<\beta\) and a positive integer \(i\). All function norms
below are supremum norms on \(\Omega\), unless another set is indicated.
For \(j>i\) abbreviate \[
 z_j=z_{ij},\qquad \omega_j=\omega_{ij},\qquad
 \mathcal L_j P=\omega_j^{-2}P(z_j),\qquad
 E_j=\mathcal E_{ij}|_\Omega .
\] Here \(\mathcal L_j\) acts on real polynomials of degree at most two,
with Euclidean norm \(|P|\) of the coefficients in the basis
\(1,Z,Z^2\). Write \(\mathbb S_j\) for the unit sphere of \(E_j\). For
nonempty compact sets of functions put \[
\begin{aligned}
 d(\mathcal U,\mathcal V)&=\min_{u\in \mathcal U,\ v\in \mathcal V}\|u-v\|,\\
 h(\mathcal U,\mathcal V)&=\max_{u\in \mathcal U}\min_{v\in \mathcal V}\|u-v\|,\\
 d_H(\mathcal U,\mathcal V)&=\max\{h(\mathcal U,\mathcal V),h(\mathcal V,\mathcal U)\}.
\end{aligned}
\] The first quantity asks how close a single pair can come. The last
asks how well each entire set approximates the other. For fixed distinct
indices both quantities are positive for the two spheres by compactness
and Corollary~5.2. Their rates as the indices grow are different.

For nonzero finite-dimensional subspaces \(E,F\), the directed gap from
\(E\) to \(F\) (see \cite[Ch.~IV]{Ka}) is \[
 \delta(E,F)=\sup_{u\in\mathbb S(E)}\operatorname{dist}(u,F).
\] The corresponding distance between unit spheres satisfies \[
 \delta(E,F)\le h(\mathbb S(E),\mathbb S(F))\le2\delta(E,F).
\] Indeed, for unit \(u\) and nonzero \(v\in F\), normalization costs at
most an additional \(|1-\|v\||\le\|u-v\|\). Nonzero vectors are dense in
\(F\). Taking the larger of the two directed gaps therefore gives the
same order as the Hausdorff distance.

Use two scales, both tending to zero, \[
 \epsilon_j=a_{j-1}(\alpha),\qquad
 \rho_j=1/T_{j-1}(\alpha).
\]

\textbf{Proposition~7.1 (minimum distance).} For every sufficiently
large \(j\) and every integer \(k>j\), \[
 d(\mathbb S_j,\mathbb S_k)\asymp_{\Omega,i}\rho_j\epsilon_j^2.
 \tag{7.1}\label{eq:7.1}
\]

\textbf{Proposition~7.2 (Hausdorff distance).} With the same
quantifiers, \[
 d_H(\mathbb S_j,\mathbb S_k)\asymp_{\Omega,i}\rho_j .
 \tag{7.2}\label{eq:7.2}
\]

The threshold for \(j\) may depend on \(i\) and \(\Omega\). In each
formula both comparison constants are positive and independent of
\(j,k\). The proof occupies the rest of Sections~7.3 and 7.4. The main
feature is that the change in the denominator is concentrated near
\(\alpha\). A numerator with a double zero there suppresses the change
by two powers of the width \(\epsilon_j\). To prove that this gain
cannot be improved, we also have to rule out cancellation by
\emph{different} numerator polynomials in the two spaces.

\textbf{Uniform control of the coordinates.} Put \(\ell=\log\alpha\) and
\(r_n=1/(\ell T_n(\alpha))\). The tower at \(\alpha\) increases to
infinity, since a finite limit would be a real fixed point. In
particular \(r_n\to0\) and \(r_{n+1}/r_n\to0\). From
\(a_{n+1}\le r_n a_n\) for \(n\ge1\) it follows that \(S_n\) converges
uniformly to a bounded positive function \(S_\infty\). With \(c_n\) as
in Section~5.2 put \(u_n=c_n a_n\). Then \[
 u_{n+1}=\frac{u_n+S_{n+1}}{LT_n},\qquad
 a_n'=-\frac{u_n}{xL},\qquad L=\log x .
 \tag{7.3}\label{eq:7.3}
\] Indeed \((c_{n+1}-c_n)a_n=S_{n+1}\). Since eventually \(r_n\le1/2\),
the recurrence first bounds all \(\|u_n\|\) and then gives
\(\|u_{n+1}\|\le C r_n\). Summing the geometric majorant of the tails of
the functions and their derivatives gives \[
 \|S_\infty-S_j\|_{C^1(\Omega)}\le C r_{j-1}.
\] This also proves \(S_\infty\in C^1(\Omega)\). In particular
\(\|a_{j-1}'\|\to0\).

Set \(z_*=1-S_i/S_\infty\), \(\omega_*=w_i z_*'\). Then \(z_j\to z_*\)
in \(C^1\) and \(\omega_j\to\omega_*\) uniformly. To see why inversion
is safe, use \[
 -(S_j/S_i)'=-\sum_{n=i}^{j-1}(a_n/S_i)'
 \ge -(a_i/S_i)'>0
\] by Lemma~3.1 and its proof. On \(\Omega\) the last function has
positive minimum, and \(S_j/S_i\) is uniformly bounded. As
\(z_j'= (S_j/S_i)'/(S_j/S_i)^2\), both \(-z_j'\) and \(-\omega_j\) are
bounded away from zero. Thus \(\mathcal L_j\) converges in operator norm
to \(\mathcal L_*P=\omega_*^{-2}P(z_*)\). Three fixed distinct points
\(y_1,y_2,y_3\) in the interior of \(\Omega\) give distinct
\(z_*(y_m)\). The limiting evaluation matrix is an invertible diagonal
matrix times a Vandermonde matrix. Continuity of matrix inversion gives,
for large \(j\), \[
 c|P|\le\max_m|(\mathcal L_jP)(y_m)|
 \le \|\mathcal L_jP\|\le C|P| .
 \tag{7.4}\label{eq:7.4}
\]

\textbf{Adjacent increments.} For the moment let \(k=j+1\). Write
\(\epsilon=\epsilon_j\), \(\rho=\rho_j\), \(T=T_{j-1}\) and
\(\Delta z=z_{j+1}-z_j\). Then \[
 \Delta z=\frac{S_i a_j}{S_j S_{j+1}},\qquad
 \Delta\omega=\omega_{j+1}-\omega_j=w_i(\Delta z)' .
 \tag{7.5}\label{eq:7.5}
\] The factors multiplying \(a_j\) have bounded \(C^1\) norms. Use
\(a_j=a_{j-1}/(LT_{j-1})\) and the decrease of \(a_{j-1}\) for the first
estimate below. For the second, \eqref{eq:7.3} gives \(|a_j'|\le C/T\). Thus \[
 |\Delta z(x)|\le C\epsilon/T(x),\qquad
 |\Delta\omega(x)|\le C/T(x).
\] The identity from Section~5.2 gives \[
 (\log T)'=\frac{S_{j-1}}{xL a_{j-1}}\ge c/\epsilon,
 \qquad T(x)^{-1}\le\rho\,e^{-c(x-\alpha)/\epsilon}.
 \tag{7.6}\label{eq:7.6}
\] In particular, for \(F_j=\mathcal L_{j+1}-\mathcal L_j\), \[
 |(F_jP)(x)|\le C|P|/T(x).
 \tag{7.7}\label{eq:7.7}
\] Here we used bounded derivatives of coefficient-normalized
polynomials on \([0,1]\) and the uniform bounds on the weights.

\textbf{Upper bounds.} Put \(P_j(Z)=(Z-z_j(\alpha))^2\) and
\(s=x-\alpha\). The bound on \(z_j'\) gives \(|P_j(z_j(x))|\le Cs^2\).
Expanding this square at \(z_j(x)\), and estimating the change of the
inverse square of the weight separately, yields \[
 |F_jP_j(x)|\le C\left(\frac{s^2}{T(x)}
       +\frac{s\epsilon}{T(x)}+\frac{\epsilon^2}{T(x)^2}\right).
\] By \eqref{eq:7.6} and boundedness of \(t^m e^{-ct}\) for \(m=0,1,2\) on the
positive ray, \(\|F_jP_j\|\le C\rho\epsilon^2\). Since \(|P_j|\ge1\),
both images have norms bounded below by \eqref{eq:7.4}. For nonzero vectors
\(u,v\) the triangle inequality gives \[
 \left\|\frac{u}{\|u\|}-\frac{v}{\|v\|}\right\|
 \le \frac{2\|u-v\|}{\|u\|}.
\] Normalizing the two images gives the upper bound in \eqref{eq:7.1}. For the
Hausdorff bound, start from any unit image in either space, use the same
polynomial in the other space, and normalize. Equations \eqref{eq:7.4} and \eqref{eq:7.7}
give the uniform upper bound \(C\rho\) in both directions.

\subsection{7.4 Resolving the perturbation at three nearby
points}\label{resolving-the-perturbation-at-three-nearby-points}

\textbf{Local scaling.} The three observation points will be
\(x_m=\alpha+m\epsilon\) for \(m=0,1,2\). They lie in \(\Omega\) for
large \(j\). Evaluate temporarily at \(x=\alpha+t\epsilon\),
\(0\le t\le2\). By the mean value theorem, \[
 \sup_{0\le t\le2}\left|
 \frac{a_{j-1}(\alpha+t\epsilon)}{\epsilon}-1\right|
 \le 2\|a_{j-1}'\|\longrightarrow0.
\] Let \(S=S_\infty(\alpha)\), \(\sigma=z_*'(\alpha)<0\),
\(w=\omega_*(\alpha)<0\). Integrating the exact derivative in \eqref{eq:7.6} over
the rescaled interval gives \[
 \frac{1}{\rho T(\alpha+t\epsilon)}\longrightarrow e^{-\gamma t},
 \qquad \gamma=\frac{S}{\alpha\ell}.
\] Indeed \(\epsilon(\log T)'(\alpha+t\epsilon)\to\gamma\) uniformly.
All limits below are uniform on this bounded \(t\) interval. From \eqref{eq:7.3}
we obtain \[
 \frac{T(x)a_j(x)}{\epsilon}\to\frac1\ell,\qquad
 T(x)a_j'(x)=-\frac{u_{j-1}(x)+S_j(x)}{x L^2}
       \to-\frac{S}{\alpha\ell^2}.
\] Consequently \eqref{eq:7.5} implies \[
 \frac{T(x)\Delta z(x)}{\epsilon}\to A=\frac{S_i(\alpha)}{\ell S^2},
 \qquad T(x)\Delta\omega(x)\to-B=-\frac1{\alpha\ell^2 S}.
 \tag{7.8}\label{eq:7.8}
\] For the second limit the derivative of \(S_i/(S_jS_{j+1})\)
contributes \(O(\epsilon)\) after multiplication by \(T\), and
\(w_i S_i=1\) cancels the remaining factor. In particular the leading
weight increment does not vanish.

\textbf{A uniformly invertible test.} For a polynomial \(P\) set \[
 Q(Y)=P(z_j(\alpha)+\epsilon Y),\qquad
 Y_j(t)=\frac{z_j(\alpha+t\epsilon)-z_j(\alpha)}{\epsilon}.
\] Then \(Y_j(t)\to \sigma t\) by uniform convergence of \(z_j'\) and
continuity of \(z_*'\). Treat \(Q\) as the free polynomial, so
\(P(Z)=Q((Z-z_j(\alpha))/\epsilon)\) may have large coefficients. On the
rescaled interval we have the exact expansion \[
\begin{aligned}
 F_jP(x)
 &= (\omega_{j+1}^{-2}-\omega_j^{-2})Q(Y_j)\\
 &\quad+\omega_{j+1}^{-2}
 \left(Q'(Y_j)\frac{\Delta z}{\epsilon}
       +\frac{Q''}{2}\left(\frac{\Delta z}{\epsilon}\right)^2\right).
\end{aligned}
\] By \eqref{eq:7.8}, \(T(x)(\omega_{j+1}^{-2}-\omega_j^{-2})\to 2B/w^3\). The
last term multiplied by \(T(x)\) is \(O(|Q|/T(x))\). Hence \[
 \rho^{-1}F_jP(\alpha+t\epsilon)
 \longrightarrow e^{-\gamma t}
 \left(\frac{2B}{w^3}Q(\sigma t)+\frac{A}{w^2}Q'(\sigma t)\right)
 \tag{7.9}\label{eq:7.9}
\] in operator norm as a map of \(Q\) to continuous functions of \(t\).
It suffices to take the limits on the three monomials. In particular the
convergence applies uniformly to all \(|Q|\le1\) even when the original
polynomial varies with \(j\).

The map \(Q\mapsto (2B/w^3)Q+(A/w^2)Q'\) is triangular in degree with
nonzero diagonal. Evaluation at \(0,\sigma,2\sigma\) is invertible, and
the three exponential factors are nonzero. The three-point map in \eqref{eq:7.9}
therefore has a uniformly bounded inverse for large \(j\). Inverting the
affine substitution defining \(Q\) costs at most \(C\epsilon^{-2}\) in
coefficient norm, since \(0<z_j(\alpha)<1\). We conclude \[
 \max_{0\le m\le2}|F_jP(x_m)|
 \ge c\rho |Q|\ge c'\rho\epsilon^2 |P| .
 \tag{7.10}\label{eq:7.10}
\] For \(P=1\) the first bound is \(c\rho\). The use of all three
evaluations prevents a \(j\)-dependent polynomial from canceling the
weight increment by its derivative.

\textbf{Allowing two independent polynomials.} For arbitrary \(P,R\) let
\(\delta\) be the maximum absolute value of
\(\mathcal L_{j+1}R-\mathcal L_jP\) at the six points \(x_m,y_m\) of the
two tests, indexed as above. At the three fixed points, \eqref{eq:7.4} and \eqref{eq:7.7}
applied to \[
 \mathcal L_{j+1}R-\mathcal L_jP
 =\mathcal L_{j+1}(R-P)+F_jP
\] give \(|R-P|\le C(\delta+\rho e^{-c_0/\epsilon}|P|)\) with \(c_0>0\).
At the other three points, combining this estimate with \eqref{eq:7.4} and \eqref{eq:7.10}
gives \[
 c\rho|Q|\le C'(\delta+\rho e^{-c_0/\epsilon}|P|).
\] Since \(|Q|\ge c'\epsilon^2|P|\) and
\(e^{-c_0/\epsilon}=o(\epsilon^2)\), the exponential term can be
absorbed. Thus \(\delta\ge c\rho|Q|\). If \(\|\mathcal L_jP\|=1\), then
\(|P|\ge1/C\), giving the desired lower bound in \eqref{eq:7.1} against every
\(R\). If instead we specify \(P=1/\|\mathcal L_j1\|\), then \(Q\) is
the same constant, bounded below. The corresponding unit function has
distance at least \(c\rho\) even from the whole second space. This
proves the lower bound in \eqref{eq:7.2} for adjacent indices.

\textbf{Uniformity in the second height.} By the \(C^1\) tail estimate
and the bounds on the weights, \[
 \sup_{k\ge j+1}\|\mathcal L_k-\mathcal L_{j+1}\|
 \le C/T_j(\alpha)=o(\rho_j\epsilon_j^2).
\] To check the last equality put \(H_n=1/a_n(\alpha)\). The ratio of
\(H_{n+1}/T_{n+1}(\alpha)\) to \(H_n/T_n(\alpha)\) is
\(\ell T_n(\alpha)^2/T_{n+1}(\alpha)\to0\). Thus
\(H_{j-1}\le T_{j-1}(\alpha)\) eventually and
\(T_{j-1}(\alpha)H_{j-1}^2/T_j(\alpha)\to0\). Normalization and \eqref{eq:7.4}
now give \(d_H(\mathbb S_{j+1},\mathbb S_k)=o(\rho_j\epsilon_j^2)\)
uniformly. The minimum distance to a fixed compact set changes by at
most the Hausdorff distance when one set is replaced, by the triangle
inequality. The same holds for the Hausdorff distance itself. This
completes the proof of Propositions~7.1 and 7.2.~\(\square\)

\textbf{Corollary~7.3 (optimal six-point evaluation).} Fix \(i\) and
\(\Omega\) as in Section~7.3. For \(\mathbf p\in\Omega^6\) let
\(A_{j,k}(\mathbf p)\) have row \(m\) given by the values at \(p_m\) of
\[
 \mathcal L_j1,\quad\mathcal L_j Z,\quad\mathcal L_j Z^2,\quad
 \mathcal L_k1,\quad\mathcal L_k Z,\quad\mathcal L_k Z^2 .
\] With Euclidean norms on both copies of \(\mathbb R^6\), for all
sufficiently large \(j\) depending on \(\Omega,i\) and uniformly in
\(k>j\), \[
 \max_{\mathbf p\in\Omega^6}\sigma_{\min}(A_{j,k}(\mathbf p))
 \asymp_{\Omega,i} \rho_j\epsilon_j^2 .
 \tag{7.11}\label{eq:7.11}
\]

\textbf{Proof.} The maximum exists by compactness and continuity.
Repeated points give a zero smallest singular value. For \(k=j+1\), the
two estimates on \(\delta\) in ``Allowing two independent polynomials''
imply \[
 \delta\ge c\rho_j\epsilon_j^2(|P|+|R|),
\] since they first control \(|P|\) and then \(|R-P|\). This proves the
lower bound for the specific six points above using the coefficient
vector \((-P,R)\). The operator tail bound preserves it for every
\(k>j\), as evaluation in Euclidean norm costs at most \(\sqrt6\) times
the supremum norm. In the other direction the vector \((-P_j,P_j)\) from
the double-zero construction has norm at least \(\sqrt2\) and gives the
matching upper bound at any six points, again using the tail bound. Thus
the optimal order is achieved by three points fixed in the interior and
three resolving the left endpoint on scale \(\epsilon_j\).~\(\square\)

Batenkov et al.~\cite{BDGY} study rectangular Vandermonde matrices with
clusters of nodes on the unit circle. In \eqref{eq:7.11} the two blocks of
columns approach one another even if the observation points stay apart.
Clustering three observations here serves a specific purpose. It lets us
measure the change of weight before it decays away from the endpoint.

The constants depend on the lower height and the interval. At the
critical base the left endpoint tower need not escape. Neither the lower
bounds nor the choice of sampling scale are asserted in that case.

\subsection{7.5 When the lower height
grows}\label{when-the-lower-height-grows}

Write \(\mathbb S_{r,s}\) for the unit sphere of
\(\mathcal E_{rs}|_\Omega\) and let \(m_N\) be the minimum of
\(d(\mathbb S_{r,s},\mathbb S_{p,q})\) over distinct pairs with
\(1\le r<s\le N\) and \(1\le p<q\le N\). This minimum is positive for
each \(N\ge3\) by Corollary~5.2 and compactness. Taking \((1,N-1)\) and
\((1,N)\) in \eqref{eq:7.1} gives an upper bound. Could it also give the order of
\(m_N\)?

\textbf{Proposition~7.4 (failure of uniform separation).} Fix
\(\eta<\alpha<\beta\) and put \(i=N-2\). For all sufficiently large
\(N\), \[
\begin{aligned}
 0<m_N &\le d(\mathbb S_{i,i+1},\mathbb S_{i,i+2})\\
 &\le C_\Omega\,\frac{T_{i-1}(\alpha)^3}
 {T_i(\alpha)\,T_{i-1}(\beta)^2}
 =o\!\left(\frac{a_i(\alpha)^2}{T_i(\alpha)}\right).
\end{aligned}
\tag{7.12}\label{eq:7.12}
\]

\textbf{Proof.} We compare the images of the constant polynomial \(1\).
All estimates here are uniform in \(x\in\Omega\) and the constants
depend only on \(\Omega\). By Section~7.3, \(1\le S_n\le C\) and
\(a_n/a_{n-1}=1/(LT_{n-1})\to0\) uniformly. In the sum of reciprocals
\(1/a_{m-1}\) up to \(m=i\), each term after a fixed index is at least
twice its predecessor. The finite initial sum is bounded by compactness.
Applying this observation to both recurrences in Section~5.2 gives \[
 \Delta_i=1+\sum_{m=2}^i S_m^2/a_{m-1}\asymp 1/a_{i-1},
 \qquad c_i\le C/a_{i-1}.
\] In particular \(c_i-\beta_i=\Delta_i/S_i\asymp 1/a_{i-1}\).
Cancelling \(M_i-\beta_i S_i=0\) in \eqref{eq:5.1} gives \[
 -\omega_{ij}=\frac{\sum_{n=i}^{j-1}(c_n-\beta_i)a_n}{xL S_j^2},
 \qquad -\omega_{i,i+1}\asymp T_{i-1}^{-1}.
\] The next numerator term is positive and at most
\(c_{i+1}a_{i+1}\le C/T_i\). The denominator changes by a relative
\(O(a_{i+1})=O(1/T_i)\). Consequently \[
 \frac{\omega_{i,i+2}}{\omega_{i,i+1}}=1+O(T_{i-1}/T_i).
\] Since \(T_i\ge\exp((\log\alpha)T_{i-1})\), the error tends uniformly
to zero. For \(f_i=\omega_{i,i+1}^{-2}\) and \(g_i=\omega_{i,i+2}^{-2}\)
the mean value theorem for the inverse square near one now yields \[
 |g_i(x)-f_i(x)|\le C\,T_{i-1}(x)^3/T_i(x).
\] The envelope on the right is decreasing for large \(i\). Indeed \[
 \frac{(\log T_i)'}{(\log T_{i-1})'}
 =\frac{S_i a_{i-1}}{S_{i-1}a_i}\longrightarrow\infty
\] uniformly, so the logarithmic derivative of the envelope is negative.
Evaluate this bound at \(\alpha\), but use
\(\|f_i\|\ge f_i(\beta)\ge cT_{i-1}(\beta)^2\) for normalization. The
distance between the two normalized images is at most
\(2\|g_i-f_i\|/\|f_i\|\) by Section~7.3. This proves the upper bound.

Finally \(H_i=\ell T_{i-1}(\alpha)H_{i-1}\le\ell T_{i-1}(\alpha)^2\)
eventually by Section~7.4. Dividing the upper bound by
\(a_i(\alpha)^2/T_i(\alpha)\) thus gives at most
\(C T_{i-1}(\alpha)^7/T_{i-1}(\beta)^2\). To compare the endpoints,
observe that \[
 \log\frac{T_m(\beta)}{T_m(\alpha)}
 \ge \log(\beta/\alpha)\,T_{m-1}(\alpha)\longrightarrow\infty .
\] Applying this divergence one level earlier gives \[
 \frac{\log T_m(\beta)}{\log T_m(\alpha)}
 =\frac{\log\beta}{\log\alpha}\,
 \frac{T_{m-1}(\beta)}{T_{m-1}(\alpha)}\longrightarrow\infty .
\] Thus \(T_m(\beta)\) eventually exceeds every fixed power of
\(T_m(\alpha)\) by a factor tending to infinity. This proves \eqref{eq:7.12}.~\(\square\)

The two endpoints play different roles. The bound for the difference is
largest at the left endpoint, while the right endpoint supplies a
growing lower bound for the normalizing factor. This mechanism requires
no zero of the numerator. It also explains why the dependence on \(i\)
in \eqref{eq:7.4} matters.

\subsection{7.6 Sharp separation for the two pairs in Proposition~7.4}\label{sharp-separation-for-the-two-pairs-in-proposition-7.4}

There are now two shrinking lengths. The change in the weight is visible
on the shorter one. We must go farther from the endpoint to see three
well-separated values of the polynomial coordinate.

\textbf{Proposition~7.5 (two moving pairs).} With the interval of
Proposition~7.4 fixed, put \(U=T_{i-1}\), \(V=T_i\) and \[
 A=U(\alpha),\qquad B=V(\alpha),\qquad D=U(\beta).
\] As \(i\to\infty\), \[
 d(\mathbb S_{i,i+1},\mathbb S_{i,i+2})
 \asymp_\Omega \frac{A}{BD^2}.
 \tag{7.13}\label{eq:7.13}
\] If the first unit function is required to have constant numerator,
the minimum distance to the second sphere is instead comparable to
\(A^3/(BD^2)\). In particular \(m_{i+2}\le C_\Omega A/(BD^2)\).

\textbf{Proof.} Use the functions \(f=f_i\) and \(g=g_i\) of Section~7.5. Put \(z=z_{i,i+1}\), \(\widetilde z=z_{i,i+2}\) and set \[
 u=z/z(\alpha),\quad v=\widetilde z/z(\alpha),\quad
 b=a_{i-1}(\alpha),\quad h=a_i(\alpha),\quad
 \lambda=h/b=1/(\ell A),\quad \ell=\log\alpha .
\] Here \(v\) is a local coordinate, unrelated to the height derivative.
The symbols \(A,B,D,b,h,\lambda\) also have local meanings in Section~7.6. Scaling both polynomial arguments by the same positive constant
leaves both spaces unchanged. Write \(Fp=g\,p(v)-f\,p(u)\), with
coefficient norm \(|p|\) as in Section~7.3. All constants below may
depend on \(\Omega\).

\textbf{Upper bound.} From \(z=a_i/S_{i+1}\) and
\(z'=S_i\omega_{i,i+1}\) we have \(z(\alpha)\asymp h\) and
\(|z'|\le C/A\). Also \(\widetilde z-z=S_i a_{i+1}/(S_{i+1}S_{i+2})\).
Hence for \(s=x-\alpha\), \[
 0<u\le1,\qquad 1-u\le Cs/b,\qquad 0<v-u\le C/V .
\] By Section~7.5, \(f,g\asymp U^2\) and \(|g-f|\le CU^3/V\). For
\(p(Z)=(1-Z)^2\) expansion gives \[
 |Fp|\le C\left(\frac{U^3}{V}\frac{s^2}{b^2}
             +\frac{U^2}{V}\frac{s}{b}+\frac{U^2}{V^2}\right).
\] For \((r,k)=(3,1),(2,1),(2,2)\) we have
\(U^r/V^k\le (A^r/B^k)\exp(-cs/h)\). Indeed \((\log V)'\ge c/h\) and
\((\log U)'/(\log V)'\to0\) uniformly. Taking suprema thus gives
\(\|Fp\|\le C(A^3\lambda^2/B+A^2\lambda/B+A^2/B^2)\le CA/B\). Moreover
\(u(\beta)\le CA/D\to0\) by the recurrence for \(a_i\) and the decrease
of \(a_{i-1}\). Thus \(\|f\,p(u)\|\ge cD^2\). Normalization proves the
upper bound in \eqref{eq:7.13}. For \(p=1\) the upper bound is already in the
proof of \eqref{eq:7.12}.

\textbf{Local limits.} Write \(S=S_\infty(\alpha)\) and
\(\gamma=S/(\alpha\ell)\). For \(n=i-1,i\), on
\(x=\alpha+t a_n(\alpha)\) with \(0\le t\le3\), \[
 a_n(x)/a_n(\alpha)\to1,\qquad
 T_n(x)/T_n(\alpha)\to e^{\gamma t}.
\] The first follows from \(\|a_n'\|\to0\) and the second by integrating
\((\log T_n)'=S_n/(xL a_n)\). All local limits below are uniform for
bounded \(t\) in this range.

We need the leading coefficients in the weight comparison. Uniformly on
\(\Omega\), \[
 \Delta_i a_{i-1}=S_i^2+o(1),\qquad
 (c_{i+1}-\beta_i)a_i=S_{i+1}+o(1).
\] Indeed the preceding term \(\Delta_{i-1}a_{i-1}\) is
\(O(a_{i-1}/a_{i-2})\), and the second identity follows by adding
\((c_i-\beta_i)a_i=O(1/U)\) to the increment of \(c_i\) multiplied by
\(a_i\). Thus the two successive numerator terms in Section~7.5 are
asymptotic to \(S_i/(LU)\) and \(S_{i+1}/(LV)\). The relative change of
denominator is \(O(a_{i+1})=o(U/V)\). It follows that \[
 -\omega_{i,i+1}\sim\frac{1}{xL^2 S_i U},\qquad
 \frac{g}{f}=1-(2+o(1))\,U/V .
 \tag{7.14}\label{eq:7.14}
\]

\textbf{Three points on the shorter scale.} At \(x=\alpha+th\),
\(U/A\to1\) since \(h/b\to0\). We have \(f(x)/f(\alpha)\to1\) by \eqref{eq:7.14},
and \[
 Y=(1-u)/\lambda\to\gamma t,\qquad
 \frac{B}{A}\frac{v-u}{\lambda}\to e^{-\gamma t}.
\] For the first limit integrate
\(-b u'=-bS_i\omega_{i,i+1}/z(\alpha)\to\gamma\) on this scale, using
\(z(\alpha)=h/S_{i+1}(\alpha)\). For the second use the exact formula
for \(\widetilde z-z\) above and \(a_{i+1}=a_i/(LV)\), which give
\(v-u\sim1/(\ell V)\) there.

Set \(q(Y)=p(1-\lambda Y)\) and \(\xi=(v-u)/\lambda\). Then
\(p(v)=q(Y-\xi)\). Expanding this quadratic and using \eqref{eq:7.14} gives \[
 \frac{B}{A f(\alpha)}Fp(\alpha+th)
 \longrightarrow -e^{-\gamma t}\bigl(2q(\gamma t)+q'(\gamma t)\bigr).
 \tag{7.15}\label{eq:7.15}
\] This is operator convergence in \(q\). The quadratic remainder after
rescaling is \(O((A/B)|q|)\), and the other coefficients converge on
each monomial. The map \(q\mapsto 2q+q'\) is triangular with diagonal 2.
Evaluation at \(0,\gamma,2\gamma\) is invertible. Since
\(f(\alpha)\asymp A^2\), \eqref{eq:7.15} yields \[
 \max_{t=0,1,2}|Fp(\alpha+th)|\ge c(A^3/B)|q|,
 \qquad |q|\ge c\lambda^2|p|.
\] The second inequality follows by substituting \((1-Z)/\lambda\) in
\(q\).

\textbf{Three points on the longer scale.} Let \(r\) be any second
polynomial, and let \(\delta\) be the largest absolute value of
\(g\,r(v)-f\,p(u)\) at the preceding points and at \(\alpha+mb\),
\(m=1,2,3\). At these latter points \(U/A\to e^{\gamma m}\), so
\(u,v\to e^{-\gamma m}\) by the recurrence for \(a_i\) and the local
limit for \(a_{i-1}\). Also \(g\asymp A^2\). Thus the three rows
evaluating \(g(r-p)(v)/A^2\) form a uniformly invertible matrix by
Vandermonde inversion. Since \(V\ge B\exp(cm b/h)\) there, boundedness
of \(u,v\) gives \[
 A^2|r-p|\le C\left(\delta+(A^3/B)e^{-c'A}|p|\right).
\] Indeed \(|Fp|\le C(U^3/V)|p|\) and \(g(r-p)(v)=g\,r(v)-f\,p(u)-Fp\).
At the shorter scale \(|g(r-p)(v)|\le CA^2|r-p|\). Combining the two
tests now gives \[
 (A^3/B)|q|\le C\left(\delta+(A^3/B)e^{-c'A}|p|\right).
\] As \(e^{-c'A}=o(\lambda^2)\), the last term can be absorbed. If
\(\|f\,p(u)\|=1\), then \(|p|\ge c/D^2\) since \(f\le CD^2\) and
\(0<u\le1\). We obtain \(\delta\ge cA/(BD^2)\) for every \(r\). For
constant \(p\) we have \(|q|=|p|\), giving the stronger lower bound
\(cA^3/(BD^2)\) even against unrestricted \(r\). This proves both
assertions.~\(\square\)

\subsection{7.7 Questions left by the
comparison}\label{questions-left-by-the-comparison}

\textbf{The absolute speed.} The ratio \(v(b)/(b\log b\,R)\) equals
\(1/B_b\). The distortion argument gives
\(R^{-2}\lesssim B_b\lesssim1\). A leading equivalent requires finer
information near the moving chord. The logarithmic conditional law by
itself divides out the unknown normalization.

\textbf{Effective separation across all pairs.} What is the sharp order
of \(m_N\)? Equation \eqref{eq:7.13} gives a sharp estimate for one choice of two
pairs. Is \(m_N\) comparable to that distance for \(i=N-2\)? Must
minimizing pairs share an index? A related question is how the best
six-point estimate changes when both lower heights vary.

\textbf{Choice of the cell.} The logarithmic forecast selects an inverse
branch in the upper half-plane. The phase result additionally specifies
a quotient and tests at its seam. Can one formulate another observation
rule from which those identifications follow? The counterexample of
Section~6.6 excludes an argument using only the unglued interior and
continuity on paired sides.

\textbf{Bracket growth.} The time test separates finite dimension from
infinite dimension. For a fixed Kneser pair one can instead filter the
generated algebra by bracket length as in the growth problem of
\cite{KK}. Infinite dimension implies unbounded filtered dimensions.
Determining their rate requires information beyond the quadratic
obstruction.

\subsection{7.8 Dependence of the
conclusions}\label{dependence-of-the-conclusions}

The arguments have two independent starting points. The exponential cell
gives the canonical speed without any probability assumption. The
threshold argument gives a logarithmic map without a choice of cell.
Once a cell is supplied, harmonic measure gives a second description of
the same speed. The normalized fields use only this scalar function and
the integer towers. In particular, Theorem~5.1 is unnecessary for
Corollary~4.3, and neither result is used to establish the phase law.

The distinction bears on the change-of-base problem \cite{5}. Here we can
differentiate and integrate using the ordinary real field from the
outset. A reconstruction problem specifies which maps and operations are
initially available. Computing a derivative externally or extending a
complex coordinate does not automatically provide a formula in such a
restricted language. The same real family can support both
investigations without turning a proof in one setting into a proof in
the other.

\section{Appendix. A nontrivial relation computed at the first three
heights}\label{appendix.-a-nontrivial-relation-computed-at-the-first-three-heights}

The rational exception in \cite{4} admits a useful calculation with only
elementary differentiations. Put \(L=\log x\), \(t=z_{12}\) and
\(u=z_{23}\). Section~3 gives
\[
t=\frac1{1+L},\qquad
u=\frac1{1+xL(1+L)} .
\]

Indeed \(T_2=x^x\) and \(T_2'=T_2(1+L)\) in the recurrence for
\(w_3/w_2\). Write \(X=xL(1+L)\) and \(Q=L^2+3L+1\). Then
\[
\omega_{12}=-\frac1{x(1+L)^2},\qquad
\omega_{23}=-\frac L{1+L}\frac{Q}{(1+X)^2}.
\]

The first formula follows from \(w_1=1\). The second uses \(dX/dx=Q\).
Set \(Y=(1+L)/(LQ)\). Directly,
\[
\frac{-u(1-u)}{\omega_{23}}=XY.
\]

To find the other presentation, observe that \(Q=(1+t-t^2)/t^2\).
Consequently
\[
\frac{-t^2}{(1+t-t^2)\omega_{12}}
=\frac{x(1+L)^2}{Q}
=XY.
\]

The identity gives a relation with the same denominator exponent on both
sides. Its first numerator contains a genuine rational denominator, in
agreement with polynomial independence. No poles of \(1/(1+t-t^2)\)
occur for \(0<t<1\). A pole outside the observed interval can matter for
algebraic classification even though the measured functions look regular
everywhere on that interval.

Taking powers produces further relations. More generally
\(-\omega_{12}^{-1}=X/(1-t)\) and \(Y\) is rational in \(t\), while
\(-\omega_{23}^{-1}=Y/u^2\) and \(X\) is rational in \(u\). For
\(i,j\ge1\) one therefore has
\[
X^iY^j=\frac{(-1)^i(1-t)^iY(t)^j}{\omega_{12}^i}
=\frac{(-1)^j u^{2j}X(u)^i}{\omega_{23}^j}.
\]

Here \(Y(t)=t^2/((1-t)(1+t-t^2))\) and \(X(u)=(1-u)/u\). This displays
the square array of indices behind the \(P^2\) count. For independence,
\(x\) and \(\log x\) are algebraically independent over the real
constants. A polynomial relation would become a finite sum of terms
\(e^{kL}P_k(L)\), impossible by dividing by the highest exponential and
letting \(L\) tend to infinity. As \(Y\) is a nonconstant rational
function of \(L\), \(L\) is algebraic over \(\mathbb R(Y)\) and
\(x=X/(L(1+L))\). Hence \(X,Y\) are also algebraically independent. The
displayed monomials are linearly independent. The classification that no
other pairs or algebraic coefficients enlarge this kernel is the harder
direction of \cite{4}, proved in Section~5 above.

\section{AI assistance}\label{ai-assistance}

ChatGPT (GPT-6.3 Astra), including the use of Codex, was used to compare
source manuscripts, investigate prior work, develop and check proofs and
examples, draft and revise this survey, and prepare and check the LaTeX source and PDF. This included the valuation
argument in Section~5.5. Anthropic Claude Opus 5.6 and Google Gemini 3.1
Pro provided four rounds of AI review. Claude Opus 5.6 proposed the
double-zero upper bound and the matching Hausdorff lower bound for
adjacent heights. ChatGPT (GPT-6.3 Astra), using Codex, checked these
proposals and developed the three-point argument for the matching
minimum-distance lower bound, the extension to all larger second heights
and the six-sample estimate. Both models reviewed these extensions in
the second round. In that round Claude Opus 5.6 proposed the
counterexample and proof underlying Proposition~7.4. ChatGPT, using
Codex, rechecked the estimates and adapted the proof for this survey.
Both models reviewed Proposition~7.4 in the third round. Claude Opus 5.6
then proposed the sharp estimate \eqref{eq:7.13} and the two-scale proof.
ChatGPT, using Codex, rederived the local limits, expanded the proof and
made explicit the lower bound for a constant first numerator against an
arbitrary second numerator. Both models reviewed Proposition~7.5 in the
fourth round. Both models also checked the formatting of the revised manuscript.

\clearpage
\section{References}\label{references}
\begingroup
\small
Numbered citations retain the numbering of the overview \cite{S}.
Lettered entries identify the overview and related literature.

\renewcommand{\section}[2]{}

\endgroup
\end{document}